%% file: bands.tex
\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=26mm,bottom=27mm]{geometry}
\usepackage{xcolor,tikz}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Three factors in Liouville and Möbius sums on quadratic values},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\Z}{\mathbb Z}
\newcommand{\EE}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\cB}{\mathcal B}
\newcommand{\cD}{\mathcal D}
\newcommand{\cI}{\mathcal I}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cP}{\mathcal P}
\newcommand{\cR}{\mathcal R}
\newcommand{\cS}{\mathcal S}
\newcommand{\cT}{\mathcal T}
\newcommand{\NN}{\mathrm N}
\newcommand{\OO}{\mathcal O}
\newcommand{\ra}{\mathfrak a}
\newcommand{\rb}{\mathfrak b}
\newcommand{\rp}{\mathfrak p}
\newcommand{\rr}{\mathfrak r}
\newcommand{\ang}{\operatorname{ang}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\br}[1]{\langle #1\rangle}
\newcommand{\entr}{\mathfrak h}
\newcommand{\rate}{\mathfrak i}
\newcommand{\etastar}{\eta_*}
\newcommand{\SW}{Siegel--Walfisz}
\newcommand{\ii}{\mathrm i}
\makeatletter
\renewcommand*\l@section{\vskip4.4pt\@dottedtocline{1}{0pt}{1.8em}}
\makeatother
\begin{document}
\begin{center}
{\LARGE\bfseries Three factors in Liouville and M\"obius sums\\[3pt]
on quadratic values\par}
\vspace{12pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}

\begin{abstract}
Let $P$ be a fixed integral quadratic with positive leading
coefficient and nonsquare discriminant. Put $L=\log X$,
$U=L^\eta$ with $0<\eta\le0.486$, and $W=\sqrt L/\log L$.
For $f=\lambda$ or $\mu$ and an interval $I\subset[X,2X]$ we prove,
with the inner sum over ordered triples,
\[
  \sum_{n\in I}f(P(n))=
     -\sum_{n\in I}\ \sum_{\substack{abc=P(n)\\
       a,c\le\sqrt{P(n)}\,e^{-U}\\ac>Xe^W}} f(a)\mu(c)+o(X).
\]
We can also require $ac\min(a,c)^3>X^2 L^{-B}$ for a fixed $B$.
Both signed factors then exceed $X^{1/4} e^{U/5}$ and
$e^{2U}\le b\ll_P X e^{-W}$. For fixed $0<\delta<1/4$ and $k=ac\le X^{5/4-\delta}$ we can
delete every term for which $k$ has a divisor between
$(k/X)L^C$ and $(X^2/k)^{1/3}L^{-C}$, with $C$ sufficiently
large in terms of $P,\delta$.

The overlap of the two sharp cutoffs leads to a truncated
M\"obius divisor sum with a linear weight. We estimate its
first absolute moment on the root moduli and transfer the
overlap to short progressions by redistributing primes
among the three factors. The reduction leaves the case
of three factors of comparable size open.
\end{abstract}

\tableofcontents
\clearpage
\input{question}
\input{two}
\input{bases}
\input{three}
\input{fourier}
\input{ramp}
\input{spread}
\input{weighted}
\input{angles}
\input{projection}
\input{common}
\input{telescoping}
\input{threshold}
\input{curve}
\input{choice}
\input{reference}
\input{references}

\end{document}

%% file: question.tex
\section{What remains of a quadratic sign sum}\label{sec:question}

For $n^2+1$ it is enough to sum $-\lambda(a)\mu(c)$ on
ordered triples
\[
  abc=n^2+1,\qquad
  X^{1/4} e^{U/5}<a,c\le \sqrt{n^2+1}\,e^{-U},\qquad
  ac> X e^W,
\]
where $X<n\le2X$, $U=(\log X)^{12/25}$ and
$W=\sqrt{\log X}/\log\log X$. More precisely, the difference
between this sum and $\sum_{X<n\le2X}\lambda(n^2+1)$ is $o(X)$.
Here $\lambda(t)=(-1)^{\Omega(t)}$, counting prime factors with
multiplicity, and $\mu$ is the M\"obius function.
Thus cancellation to within $o(X)$ on these triples would
give the mean zero predicted by Chowla for this polynomial
\cite[Conjecture~2, p.~349]{CFMRS}. Each factorization must
be counted, and we will use bounds for moments of the
multiplicity.

Fix throughout
\begin{equation}\label{eq:poly}
    P(n)=An^2+Bn+C\in\Z[n],\quad A>0,\quad
          \Delta=B^2-4AC\ \text{nonsquare},\qquad
           f\in\{\lambda,\mu\}.
\end{equation}
Both signs of $\Delta$ are allowed. We take $X$ sufficiently large,
$I\subset[X,2X]$ an interval. All logarithms are natural.
The upper limit for our exponent comes from choosing which
of two factors should receive each prime in a certain range.
For $0<t<1$ put $\entr(t)=-t\log t-(1-t)\log(1-t)$ and set
\begin{equation}\label{eq:entropy}
    \theta=1-\frac1{\log4},\qquad \upsilon=1-\theta,\qquad
    \etastar=\frac{\log4-1}{\log4-\entr(\theta)}
                         =0.4861383053\ldots .
\end{equation}
We use
\begin{equation}\label{eq:sizes}
 L=\log X,\qquad \ell=\log L,\qquad H_n=\sqrt{P(n)},\qquad
 U=L^\eta,\quad 0<\eta<\etastar.
\end{equation}
All factors are positive integers and sums over factorizations
are ordered. Constants and rates of convergence may depend on
$P$ and all fixed parameters. All estimates for $I$ are uniform.

\begin{thm}\label{th:three}
For $U\le W\le\sqrt L$ one has
\begin{equation}\label{eq:main}
 \sum_{n\in I}f(P(n))
   =-\sum_{n\in I}\ \sum_{\substack{abc=P(n)\\
       a,c\le H_n e^{-U},\quad ac>Xe^W}}f(a)\mu(c)
                        + O_P(X W^2/L)+o(X).
\end{equation}
For a sufficiently large fixed $B_0$ we may also impose
\begin{equation}\label{eq:curve}
                       ac\min(a,c)^3>X^2 L^{-B_0}.
\end{equation}
Alternatively, for any fixed $\epsilon>0$ we may impose just
$\min(a,c)>X^{1/4}e^{(1/4-\epsilon)U}$ in addition to the
conditions in \eqref{eq:main}.
\end{thm}

Take $W=\sqrt L/\ell$ so the whole error is $o(X)$.
The identity $abc=H_n^2$ gives $e^{2U}\le b<P(n)/(Xe^W)$.
Since $W-U\to\infty$, each prime dividing a value represented on the
right is at most $H_n e^{-U}$. This conclusion is about the
support of a signed sum. It does not assert cancellation on
the complementary set of arguments taken by itself.

\subsect{Looking inside the two factors}
For a given $k=ac$ the test in \eqref{eq:curve} uses a particular
divisor, namely $\min(a,c)$. We can also look for a divisor made
up of primes from both factors. Put
\begin{equation}\label{eq:interval}
     \cD_J(k)=
       [(k/X)e^J,\ (X^2/k)^{1/3}e^{-J}] .
\end{equation}

\begin{thm}\label{th:div}
Take $W=\sqrt L/\ell$ in \eqref{eq:main} and impose
\eqref{eq:curve}. Fix $0<\delta<1/4$ and set $V=\sqrt L\,\ell^2$.
For $C_1$ sufficiently large in terms of $P,\delta$, delete
all triples satisfying
\begin{equation}\label{eq:delete}
 \begin{gathered}
     k=ac\le X^{5/4}e^{-V},\qquad
              d\in\cD_J(k)\ \text{for some }d\mid k,\\
      J=C_1\ell\quad(k\le X^{5/4-\delta}),\qquad
      J=C_1\ell^2\quad(k>X^{5/4-\delta}).
 \end{gathered}
\end{equation}
Then \eqref{eq:main} still holds with error $o(X)$.
\end{thm}

For instance, take $a=X^{0.52+o(1)},c=X^{0.58+o(1)}$.
These sizes satisfy \eqref{eq:curve}. A divisor of size
$X^{0.24+o(1)}$ of their product triggers the deletion.
If $a,c$ themselves are primes of these sizes, none of
$1,a,c,ac$ lies in the interval, so the triple stays.
The test counts a triple only once however many divisors work.
For $k>X^{5/4}$ the interval in \eqref{eq:interval} is empty.
In particular the point $(2/3,2/3)$ in Figure~\ref{fig:range}
survives. Neither theorem proves polynomial Chowla.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=9.6cm,y=6.55cm,>=stealth,font=\small]
\fill[ink!9] (.25,1)--(.33333,.66667)--(.66667,.33333)--(1,.25)--(1,1)--cycle;
\fill[ink!28] (.25,1)--(.33333,.66667)--(.66667,.33333)--(1,.25)--cycle;
\draw[->] (0,0)--(1.11,0) node[below] {$u$};
\draw[->] (0,0)--(0,1.14) node[left] {$v$};
\draw[ink,thick] (.25,1)--(.33333,.66667)--(.66667,.33333)--(1,.25)--(1,1)--cycle;
\draw[ink,dashed] (.25,1)--(1,.25);
\draw[ink!65,densely dotted] (.33333,.66667)--(.33333,0)
   (.66667,.33333)--(.66667,0) (0,.33333)--(.66667,.33333)
   (0,.66667)--(.33333,.66667)
   (.25,1)--(.25,0)
   (0,.25)--(1,.25);
\foreach \p/\s in {.25/{1/4},.33333/{1/3},.66667/{2/3},1/1}
  {\draw (\p,0)--(\p,-.012) node[below,font=\footnotesize] {$\s$};
   \draw (0,\p)--(-.009,\p) node[left,font=\footnotesize] {$\s$};}
\fill[ink] (.66667,.66667) circle (1.7pt) node[above right] {$(2/3,2/3)$};
\fill[ink] (.52,.58) circle (1.7pt);
\draw[ink] (.52,.58)--(.255,.49) node[left,fill=white,inner sep=2pt] {\footnotesize $(0.52,0.58)$};
\end{tikzpicture}
\caption{Limiting region for $u=\log a/L$, $v=\log c/L$ after
\eqref{eq:curve}. Its lower edges lie on $4u+v=2$, $u+v=1$
and $u+4v=2$. In the darker strip below $u+v=5/4$ the
factorization of $ac$ can give a further deletion. The drawing
omits the shrinking margins.}\label{fig:range}
\end{figure}

\subsect{Earlier results}
Borwein, Choi and Ganguli \cite[Theorems 2.2 and 2.3]{BCG}
give a criterion for infinitely many sign changes on
quadratic values. Ter\"av\"ainen \cite[Theorem 2.3]{Ter}
proves that both signs occur infinitely often for products
of distinct translates of $n^2+1$. For averages with varying
coefficients see Browning, Sofos and Ter\"av\"ainen
\cite[Theorem 1.5]{BST} and Grimmelt, Merikoski, Pandey and
Pascadi \cite[Theorem 1.3]{GMPP}. For the fixed polynomial
\eqref{eq:poly}, our earlier preprints give positive lower
density for each Liouville sign \cite[Theorem 1.1]{Quad} and
cancellation on particular sparse sets of arguments
\cite[Theorems 1.1--1.3]{Roots}. Theorem 1.3 of \cite{Sectors}
gives the triple sum with all three factors at most $H_n$
and error $O_P(X\ell^3/L^2)$. We obtain the simultaneous restrictions
in Theorems~\ref{th:three} and \ref{th:div} at the cost of
a less precise remainder.

We use two sets of inputs from the preprints
\cite{Quad,Roots,Sectors}. The first concerns quadratic forms,
their angles and prime divisors. We need an unequal allocation of primes in
an intermediate range. The share $\theta$ for the modulus
allows enough exchanges to shorten a logarithmic interval.
The share $\upsilon$ for the quotient still leaves enough to
compare two terms in a progression. We prove the required
extensions in Sections~\ref{sec:weighted}--\ref{sec:common}.
The second consists of estimates of Types I and II for roots
of quadratic congruences. For the power range of the latter
see also Grimmelt and Merikoski \cite[Theorem 1.5]{GQ}
for $An^2+C$ with $C>0$ squarefree, $(A,C)=1$, smooth
test on $n$ and squarefree support for the short variable. Theorem~\ref{th:div}
uses the existence of a divisor in an interval, a question
studied for integers by Ford \cite{Ford} and for polynomial
values by Ford and Qian \cite{FQ}. Here we have to remove
a family from a signed sum while keeping its local density
under control. Counting eligible products with multiplicity
would alter the sum.

\subsect{Plan}
Section~\ref{sec:two} gives the two estimates needed for
\eqref{eq:main}. The first concerns the overlap of two
inequalities. Sections~\ref{sec:bases}--\ref{sec:common}
treat it by a Fourier estimate and a mean over progressions.
The second concerns $ac$ close to $X$.
Sections~\ref{sec:telescope}--\ref{sec:curve} treat it and
finish Theorem~\ref{th:three}. Sections~\ref{sec:choice}
and \ref{sec:reference} prove Theorem~\ref{th:div}.

%% file: two.tex
\section{Two cutoffs and one overlap}\label{sec:two}

Write $\mathbf1$ for the constant arithmetic function one.
The identity $f=f*\mathbf1*\mu$ puts the two signs on either
side of a free factor. To restrict $a,c$ in $abc=P(n)$
it suffices to subtract each of the two tails and add back
their intersection. In particular we need no initial cutoff
on the free factor $b$.

Set $R_n=H_n e^{-U}$. The following two propositions are the
main steps of the proof.
\begin{prop}\label{prop:overlap}
With \eqref{eq:poly} and \eqref{eq:sizes},
\begin{equation}\label{eq:overlap}
       \sum_{n\in I}\ \sum_{\substack{abc=P(n)\\a,c>R_n}}
                              f(a)\mu(c)=o(X).
\end{equation}
\end{prop}
\begin{prop}\label{prop:product}
Write $\rho(k)$ for the number of roots of $P$ modulo $k$ and
$\mathcal E_n(k)=\ind_{k\mid P(n)}-\rho(k)/k$. For
$U\le W\le\sqrt L$,
\begin{equation}\label{eq:prod}
   \sum_{n\in I}\sum_{\substack{a,c\le R_n\\ ac\le X e^W}}
                   f(a)\mu(c)\mathcal E_n(ac)
                          \ll_P X W^2/L+o(X).
\end{equation}
\end{prop}

Here is the deduction. Put $m=P(n)$. Summing first over $bc$
shows that the tail $a>R_n$ has weight $f(m)$ exactly.
For $f=\mu$ the other tail has the same weight. For $f=\lambda$
use $\lambda*\mathbf1=\ind_{\mathrm{squares}}$.
The tail $c>R_n$ then has weight
\[
          \lambda(m)-\sum_{\substack{t^2\mid m\\t^2\ge H_n e^U}}
                                                   \mu(m/t^2).
\]
The last sum costs $O_{P,\eps}(X^{2/3+\eps})$ in total by
\cite[Section 18]{Sectors}. Indeed for $t\ll X^{2/3}$ sum
$O_P(\rho(t^2)(1+X/t^2))$ over $t\gg\sqrt X$.
For larger $t$, each $u=m/t^2\ll_P X^{2/3}$ gives
$O_P(1+\log X)$ solutions by the norm equation
$(2An+B)^2-4Au t^2=\Delta$. If $4Au$ is square, factor the
difference. Otherwise the principal ideal of an element
of norm $\Delta$ divides $(\Delta)$, with $O_P(1)$ possibilities
in the real quadratic field. Its two absolute values lie
between $c_P/X$ and $C_P X$, and the absolute values of units
larger than one are at least $(1+\sqrt5)/2$ by trace and norm.

Thus Proposition~\ref{prop:overlap} gives \eqref{eq:main}
without the lower bound on $ac$. We can first replace
$\ind_{ac\mid P(n)}$ by $\mathcal E_n(ac)$ over the entire
rectangle $a,c\le R_n$, then use Proposition~\ref{prop:product}
and reverse the replacement on $ac>Xe^W$. The estimates below
justify both changes to any logarithmic accuracy.

\subsect{Local densities}
Let $\chi$ be the primitive quadratic character of
$\mathbb Q(\sqrt\Delta)$. Apart from finitely many primes,
$\rho(p^j)=1+\chi(p)$ for $j\ge1$. At fixed exceptional
primes $\rho(p^j)\ll_P1$, by completing the square and
using $\Delta\ne0$. In particular $\rho(k)\ll_P\tau(k)$,
where $\tau$ counts divisors. We shall use
\begin{equation}\label{eq:mom}
      \sum_{n\in I}\tau(P(n))^h\ll_{h,P} X L^{O_h(1)},\qquad
      \sum_{k\le C_P X^2}\tau(k)^h/k\ll_{h,P} L^{O_h(1)}
\end{equation}
for fixed $h\ge0$. For the first use the small divisor bound
\cite[(6.3)]{Sectors} on $P(n)$, with the size parameter squared
and a fixed power of $\tau$ on divisors up to $X^{1/2}$.
Counting in progressions and the second estimate suffice.
The latter follows by an Euler product.

Put $u=\mu*(\mu\chi)$. For every fixed $A_0>0$ the prime
number theorem in M\"obius form at fixed modulus gives
\begin{equation}\label{eq:pnt}
           \sum_{i\le e^t}\frac{u(i)}{i}
                       \ll_{A_0,P}(1+t)^{-A_0}\qquad(t\ge0).
\end{equation}
Use the hyperbola method at $e^{t/2}$ for the unweighted sum
and partial summation, noting that the full harmonic sum
is zero by the pole of $\zeta$. In the Dirichlet series of
$f(a)\mu(c)\rho(ac)$ extract one factor
$1/(\zeta(s)L(s,\chi))$ in each variable. The remaining
coefficients $g(l,l')$ satisfy
\begin{equation}\label{eq:correct}
             \sum_{l,l'}\frac{|g(l,l')|}{(ll')^{3/4}}\ll_P1,
\end{equation}
since the linear coefficients at good primes agree before
extraction. This proves that
\[
        \sum_{a,c\le R_n} \frac{f(a)\mu(c)\rho(ac)}{ac}
                                              \ll_{A_0} L^{-A_0}
\]
by \eqref{eq:pnt} for $l,l'\le\sqrt{R_n}$ and
\eqref{eq:correct} elsewhere. On the rectangle with $ac>Xe^W$
both variables are $\gg_P e^{U+W}$. For a fixed $a$, the
allowed $c$ form an interval, also if we impose
\eqref{eq:curve} or the lower cutoff in Theorem~\ref{th:three}.
Apply \eqref{eq:pnt} in $c$ alone for $l'\le e^{W/2}$,
using the absolute harmonic sum of $|u|$ in the other
variable. This costs powers of $L$, absorbed by increasing
the exponent in \eqref{eq:pnt} since $W\ge L^\eta$.
The contribution from $l'>e^{W/2}$ is negligible by
\eqref{eq:correct}. This proves the claimed changes.
We check the stronger restriction of Theorem~\ref{th:div}
separately in Section~\ref{sec:reference}.

\subsect{Where a linear weight occurs}
Return to \eqref{eq:overlap}. Write
\[
           r=bc,\quad d=a=P(n)/r,\qquad
                   x=U-\log(r/H_n).
\]
The two inequalities become $0<x<2U-\log b$.
Choose a smooth nonnegative $\psi$ of compact support on
$\R$ with integral one, put $\psi_U(x)=\psi(x/U)/U$, and write
\begin{equation}\label{eq:window}
   J_y(x)=\ind_{0<x<y}-y_+\psi_U(x),\qquad
   B_y(r)=\sum_{b\mid r}\mu(r/b)(y-\log b)_+ ,
\end{equation}
where $y_+=\max(y,0)$. We have two sums to bound by $o(X)$,
\begin{align}
  &\sum_{n\in I}\sum_{rd=P(n)} f(d)
         \sum_{b\mid r}\mu(r/b)J_{2U-\log b}(x),\label{eq:zero}\\
  &\sum_{n\in I}\sum_{rd=P(n)}
                   f(d)B_{2U}(r)\psi_U(x).             \label{eq:mass}
\end{align}
The first involves windows of integral zero. In the second,
the length of the interval has become a weight on the modulus.
In both sums $r=X\exp(O_P(U))$.

%% file: bases.tex
\section{Divisor pairs and local observations}\label{sec:bases}

We recall the counting results from \cite[Sections 3--5]{Roots}
and detail the extensions of range used below. Throughout, $p$
denotes a rational prime. A good prime is one above 5
prime to $2A\Delta$. In a list we may omit a further fixed
initial interval of primes. Write $t_p=\log p$ and $t_D=\sum_{p\in D}t_p$.

\subsect{Bases}
Take one representative $Q$ of each proper class of integral
binary quadratic forms of discriminant $\Delta$, including
imprimitive forms and taking the positive forms in the definite
case. The list is finite. Write
$[v,w]_Q=Q(v+w)-Q(v)-Q(w)$.
For $rd=P(n)$ the form $[d,2An+B,Ar]$ gives a unique orbit
of bases $(v,z)$ under proper automorphisms, with
\begin{equation}\label{eq:basis}
 \det(v,z)=1,\qquad Q(v)=d,\quad Q(z)=Ar,\quad [v,z]_Q=2An+B .
\end{equation}
The integrality conditions on the right are congruences at a
fixed modulus. We may treat one form and one such residue at
a time for positive upper bounds.

Put $T=L/\ell^4$. On the bases, observe primes $p\le e^T$
away from the fixed modulus. The local model uses independent
uniform matrices of determinant one modulo prime powers.
A column in a primitive direction is uniform among primitive
columns. At a good split prime the projective zeros are two
distinct points. Thus for $j\ge1$
\begin{equation}\label{eq:local}
   \Prob(p^j\mid Q(v))=\frac{2}{(p+1)p^{j-1}} .
\end{equation}
At an inert good prime the probability is zero. At fixed
primes, even after imposing the fixed classes, the tail
for the valuation in $r$ or $d$ is $O_P(p^{-j})$.
Indeed take either chart of a primitive column and use the
bounded number of roots of the dehomogenized form at this
prime. The fixed divisor $A$ changes only the constant.
Two distinct directions modulo $p$ have uniform ordered
distinct images on the projective line, so the probability
that both are zeros is $2/(p(p+1))$. In particular at a
good split prime
\begin{equation}\label{eq:single}
           g_p=\Prob(p\parallel rd)=4/p+O(p^{-2}).
\end{equation}
Conditionally on a single occurrence the two columns are
equally likely. The same calculation works for the columns
$v,v+kz$ when $p\nmid k$.

\subsect{Precision of the comparison}
We use \cite[Lemma 2.1]{Quad} and the arguments of
\cite[Lemmas 4.1, 4.2 and 5.1]{Roots}. For $1\le Y\le Z_0$
the first of these results counts
$\left(\begin{smallmatrix}a&u\\c&b\end{smallmatrix}\right)$
of determinant $k>0$ with primitive first column in any one
admissible class modulo $q$, with $a\asymp\sqrt Y$,
$|c|\ll\sqrt Y$ and $|u|\ll Z_0/\sqrt Y$ in intervals,
$q\le Z_0$. An admissible class has the given determinant
and $(a,c,q)=1$.
The main measure for the three coordinates is
\begin{equation}\label{eq:matrix}
  \frac{\dd a\dd c\dd u}{a\,\zeta(2)J(q)},\qquad
    J(q)=q^3\prod_{p\mid q}(1-p^{-2}),
\end{equation}
with error $O_\epsilon(\sqrt k\,Z_0^{1+\epsilon}Y^{-1/4})$ for each $\epsilon>0$.
There are $J(q)$ classes. One can change the pivot by a
rotation through a multiple of $\pi/2$ and transform $Q$
accordingly. In a box of this size the unrestricted volume
is $O(Z_0)$. For $Z_0=Y$ this is the equal scale estimate
of \cite[Lemma 4.1]{Roots}. Modulo a divisor of $k$ the second column is a
uniform multiple of the first if the second primitivity
condition is dropped. We use this last assertion only
in upper bounds.

For \eqref{eq:basis}, take a dyadic range $r\asymp R$,
$R=X\exp(O(U))$, and $n/X$ in a fixed positive compact
interval. The counting measure is bounded in the main
term by
\begin{equation}\label{eq:volume}
                      O_P(X)\,\dd(n/X)\dd x .
\end{equation}
Indeed, adapt the grid in \cite[Lemma 4.2]{Roots} with
$Y=X^2/R$ and $Z_0=\max(X,Y)$. The second column may
be larger than the first, since $R$ can exceed $X$.
Choose representatives in a fixed period for the
first vector and take its pivot positive. In real signature
the other vector is on the same component, by the positive
polar product. With $v/\sqrt Y=\xi$ and $h=u/(a\sqrt{R/Y})$
the limiting coordinates are
\[
           n/X=hQ(\xi)/A+O_P(X^{-1}),\qquad
           r/R=h^2Q(\xi)/A+O_P(X^{-1}).
\]
Here $Q(\xi),h$ are in fixed compact subsets of $(0,\infty)$.
The Jacobian in $Q(\xi),h$ is $h^2Q(\xi)/A^2$ in
absolute value for the leading terms. The measure in
\eqref{eq:matrix} apart from constants becomes
$X\dd\xi_1\dd\xi_2\dd h/J(q)$. The change from $r/R$ to $x$
at given $n/X$ has bounded Jacobian in both directions.
At each $x$ only boundedly many dyades are possible.
Use a grid of side $X^{-1/100}$ in
$a/\sqrt Y,c/\sqrt Y,u/\sqrt R$. Then $|u|\ll\sqrt R=X/\sqrt Y$.
The total matrix error per class is
$O_\epsilon(X^{3/100} Z_0^{1+\epsilon}Y^{-1/4})$, and the total boundary
volume is $O(X^{99/100+o(1)})$ for a bounded number of cuts
in $x,n/X$. These remain power savings for small $\epsilon$,
since $Y,Z_0=X^{1+o(1)}$. Single points in $x$ have
zero volume. For $R\asymp X/K$, $K\le L$, one may also
cut $n+kr$ on a fixed scale $X$, $|k|\ll K$, as in the
cited lemma.

At each prime one may observe a bounded number of events
of probability $O(1/p)$, with the whole local matrix recorded
on activation. A second such experiment on the inactive
primes may depend on the first list, using the same matrices.
For any test of the observations of absolute value $\le L^{C_0}$,
$C_0$ fixed, the integral comparison in the basis count has
error $O_N(X L^{-N})$ for each fixed $N$. Congruence
conditions at fixed primes are included in the volume.
For equal scale determinant boxes with $k\le L^{O(1)}$
and $X^{4/5}\le Y=Z_0\le X^{6/5}$, the error is
$O_N(Y L^{-N})$. Here the same grid at scale $\sqrt Y$
in all three coordinates costs
$O_\epsilon(X^{3/100}\sqrt k\, Y^{3/4+\epsilon})$ per class.
Cutting the first norm in an interval in a positive
compact range after division by $Y$ costs $O(YX^{-1/100})$
in boundary volume, by homogeneity. Use a primitive first
column and retain the multiple modulo a divisor of $k$
when the observed primes are coprime to $k$.

We specify the uniformities we need. In the proof of
\cite[Lemma 5.1]{Roots} truncate lists and the
inclusion-exclusion for inactivity at $h_0=\lfloor\ell^2\rfloor$.
The factorial tail $(C\ell)^{h_0}/h_0!$ absorbs any power of $L$,
including the total masses from the lists prescribed in the
two stages. At primes of logarithm at most $2U$ we can read
exponents up to $\lceil\ell^2\rceil$ on activation. Indeed
the product of all moduli in a term, and the number of terms
and classes including the choices of the primes, are bounded by
\[
           \exp(O(h_0 T+h_0^2 U+h_0\log h_0))=X^{o(1)}.
\]
At the finitely many fixed primes lift the prescribed classes
to the needed precision. Larger valuations can be discarded,
since
\[
  \sum_{p\le e^{2U}}\#\{n\in I:p^{\lceil\ell^2\rceil}\mid P(n)\}
             \ll_P X\sum_p p^{-\lceil\ell^2\rceil}+e^{2U}.
\]
Use \eqref{eq:mom} to insert multiplicities. This also covers
the corresponding tails in the model. For the real tests
one may take step functions with $X^{o(1)}$ intervals
depending on each retained record. The matrix and boundary
errors absorb that many endpoints. For the factorial remainder
one bounds the original test by its supremum on the whole
box and uses the class proportions there, before counting
endpoints. This is the order of the comparison in the proof
of that lemma.

\subsect{From groups of assignments to integrals}
We describe how we will sum the positive bounds below. In a group
with fixed $n$, distribute $j$ simple primes freely between
$d$ and $r$, holding the remaining two parts fixed.
Write $D$ for those assigned to $r$. Then $x=u-t_D$, where
$u$ is the value for $D=\varnothing$. Suppose the varying
part of the summand is $F_D(x)$ and $|F_D|\le A_D$.
Write
\[
  F_*(u)=2^{-j}\sum_D F_D(u-t_D),\qquad
  A_*(u)=2^{-j}\sum_D A_D(u-t_D).
\]
Charge each assignment
\begin{equation}\label{eq:charge}
             A_D(x)\frac{|F_*(x+t_D)|}{A_*(x+t_D)},\qquad
                          0/0=0.
\end{equation}
Their sum equals the absolute value of the group sum.
Any invariant factor can first be bounded in absolute value.
The quotient is at most one, and can be evaluated from the
assignment, the list and the current $x$. Apply the comparison
above with \eqref{eq:volume} to these positive charges,
integrate over the whole line in $x$ and translate to $u$.
The observed assignment is uniform under the model given
the list. Its average cancels the denominator exactly.
We obtain the upper bound $O_P(X)\EE\norm{F_*}_1$, with
any other local majorants included in the expectation,
up to the comparison error.

In each use the charges are supported on $|x|\ll U$.
For factors bounded by a fixed power of $\tau(P(n))L$ we
can first bound the number of recorded primes by $C\ell$
and the majorant by $L^{C'}$, with an arbitrarily small
logarithmic error by \eqref{eq:mom} and the corresponding
product moments. Choose the fixed constants large enough.
These cuts are made on quantities invariant in the group,
such as the total number of positions or $\tau(P(n))$.
After bounding by positive charges we drop any restriction
on $\tau(P(n))$ itself, which the lists need not determine. Replace smooth parts of $F_D$ by steps of
width $L^{-C''}$ before forming the quotient, keeping sharp
endpoints exactly. The error is paid on the original sum
by the same moments and on the integral by the triangle
inequality, taking $C''$ large after the preceding constants.
The resulting quotients are step functions of the allowed
complexity. This argument uses no continuity of a quotient
with small denominator.

%% file: three.tex
\section{A prime with three possible destinations}\label{sec:three}

Consider the sum \eqref{eq:zero}. In \eqref{eq:basis} let
the movable primes be the good split primes above a fixed
constant, with $t_p\le T$ and $p\parallel P(n)$.
Let $\cS$ be those with $t_p\le 2U$, and $\cT$ the others.
In the model they are two independent lists of independent
choices, with probabilities \eqref{eq:single}.

Write $r_0,d_0$ for the parts outside these lists. For
$D\subset\cS$ and $E\subset\cT$ assigned to $r$, write
$b=q_0\prod_{p\in Q}p$ with $q_0\mid r_0$ and $Q\subset D$.
This covers every contributing $b$, since $\log b<2U$.
The sign is
\begin{equation}\label{eq:triple}
    f(d)\mu(r/b)=f(d_0)\mu(r_0/q_0)
                    (-1)^{|\cS|+|\cT|}(-1)^{|Q|}.
\end{equation}
In particular the zero values for M\"obius are preserved.
Fix $q_0$ with $\log q_0<2U$, and put $h=2U-\log q_0$.
With $j=|\cS|$, $m=|\cT|$ define
\begin{align}
 G(x)&=2^{-j}\sum_{D\subset\cS}
               \sum_{Q\subset D}(-1)^{|Q|}J_{h-t_Q}(x-t_D),
                                                         \label{eq:G}\\
 \nu&=2^{-m}\sum_{E\subset\cT}\delta_{t_E},              \label{eq:nu}
\end{align}
where $\delta_t$ denotes unit point mass at $t$.
The normalized group sum has varying part $\nu*G$. The
factor $2^{-j}$ averages the two choices of column, while
the sum over $Q$ is unnormalized.

For instance if $\cS=\{p\}$, twice the first expression is
\[
             J_h(x)+J_h(x-t_p)-J_{h-t_p}(x-t_p).
\]
The minus sign comes from putting $p$ in $b$ instead of $c$.
It is useful also when $t_p$ is large compared with the
width of a transition at one endpoint.

\begin{lem}\label{lem:zero}
Take the laws above, omitting primes of $q_0$ from $\cS$.
Uniformly for $0\le h\le2U$ one has
\[
      \EE\norm{\nu*G}_1
       \ll C_2^{\omega(q_0)}L^{-\kappa+
                           \eta(2-\sqrt2-5/12)+o(1)},\qquad
                   \kappa=3/2-\sqrt2.
\]
Here $\omega$ counts distinct prime factors.
\end{lem}

The exponent is negative. Indeed
even for $\eta=1/2$ it equals $\sqrt2/2-17/24<0$
by $2<(17/12)^2$.
To deduce \eqref{eq:zero}, use \eqref{eq:charge} with
majorant $\sum_{Q\subset D}|J_{h-t_Q}(x)|$ on the
assignment $(D,E)$ after omitting the fixed sign in
\eqref{eq:triple}. For $p^i\parallel q_0$ at a good prime
in the movable range we must have $p^i\mid r$ and
$p^2\mid rd$. This costs $O_P(p^{-\max(2,i)})$, by the
two-direction calculation for $i=1$ and \eqref{eq:local}
otherwise. At the finitely many remaining possible primes
use $O_P(p^{-i})$. These conditions remove the primes of
$q_0$ from the list and leave all other trials unchanged.
Their multiplicative majorant is summable over $q_0$
even after multiplication by $C_2^{\omega(q_0)}$.

For clarity about the comparison error in this summation,
the extra modulus can be taken to be $q_0\rad(q_0)$,
where $\rad$ is the product of the distinct prime divisors.
This modulus and the number of $q_0$ are $X^{o(1)}$.
First fix their classes. Their proportions multiply the
factorial remainders for the other primes, as in
\cite[Lemma 5.1, part 3]{Roots}. The power savings on matrix
and boundary errors allow summation over all the classes.
In estimating the errors from step approximation one counts
each $q_0$ among the divisors of $P(n)$. This proves that
the sum in \eqref{eq:zero} is $o(X)$ once Lemma~\ref{lem:zero}
is established.

%% file: fourier.tex
\section{Two copies of the auxiliary frequency}\label{sec:fourier}

We use $\widehat F(\xi)=\int_\R F(x)e^{-\ii\xi x}\dd x$,
$\br{x}=1+|x|$ and $\br{x}_U=\min(U,\br{x})$.
A second Fourier variable in \eqref{eq:G} will impose the
cutoff on $t_Q$. We keep both copies of this variable
when squaring. Their difference gives an integrable estimate
for the resulting convolution.

\subsect{The transform of the window}
Put $b=U\xi$ and $t=h/U\in[0,2]$ in this section.
Take a smooth compactly supported $\chi_0$ equal to one
on $[0,2]$, and put
\[
  D_{b,t}(s)=\chi_0(s)\ind_{s<t}
       \left(\frac{1-e^{-\ii b(t-s)}}{\ii b}
                              -(t-s)\widehat\psi(b)\right).
\]
Its value is zero for $b=0$. We have
\begin{equation}\label{eq:D}
       |\widehat D_{b,t}(u)|\ll
            \frac{\min(1,|b|)}{\br{u}\br{b-u}}.
\end{equation}
For $|b|\le2$, $\widehat\psi(0)=1$ gives $O(|b|)$
for the $L^1$ norm and for the total variation of the
distributional second derivative. The function vanishes at
the moving endpoint. For $|b|>2$ the term with
$\widehat\psi(b)$ satisfies \eqref{eq:D} by rapid decay
and two integrations by parts. With
$A_t(s)=\chi_0(s)\ind_{s<t}$, the numerator in the other
transform is
$\widehat A_t(u)-e^{-\ii bt}\widehat A_t(u-b)$.
Use $\widehat A_t(v)\ll1/\br v$ for $|u|\le2|b|$.
Beyond this range the boundary terms are a common multiple
of $e^{-\ii ut}$ times $1/u-1/(u-b)$, with remainder
$O(1/u^2)$ by another integration by parts.
Division by $|b|$ proves the claim.

Fourier inversion at $s=t_Q/U$ now gives
\begin{align}
 \widehat G(\xi)
   &=\frac{U}{2\pi}\int_\R\widehat D_{b,t}(u)\Pi(b,u)\dd u,
                                                        \label{eq:aux}\\
 \Pi(b,u)&=\prod_{p\in\cS}
        \frac{1+e^{-\ii b t_p/U}-e^{-\ii(b-u)t_p/U}}2 .   \label{eq:tri}
\end{align}
The three terms of the numerator correspond respectively to
$p\notin D$, $p\in D\setminus Q$, $p\in Q$. The inversion
is absolute by \eqref{eq:D}, including at $t_Q=h$.

\subsect{A product estimate}
In the small list take $v=4/3$ and $\sigma=v/2=2/3$.
For any fixed $B_1$ and $|w|\le L^{B_1}$,
\begin{equation}\label{eq:cos}
   \sum_{p\ {\rm eligible\ for}\ \cS}g_p\cos(w t_p/U)
     =2\log(U/\br{w}_U)+O_{B_1}(\log\ell+1+\omega(q_0)).
\end{equation}
Indeed, dropping $t_p\le\ell^3$ costs $O(\log\ell)$
by Mertens' theorem in fixed progressions, and the primes of
$q_0$ cost $O(\omega(q_0))$. Above this threshold use the
prime number theorem in fixed progressions with remainder
$O(y e^{-c\sqrt{\log y}})$, followed by partial summation.
This gives the integral of $2\cos(w t/U)/t$ up to $2U$,
with error $O_{B_1}(1)$. Split at $U/|w|$ and integrate
by parts thereafter. We use these forms of the prime number
theorem and the \SW\ theorem below as in \cite[Chapter 5]{IK}.

For $|b|\le L^{20}$ and $|u|,|w|\le L^{60}$ we claim
\begin{align}
 &\left|\EE\,v^j\Pi(b,u)\overline{\Pi(b,w)}\right|
   \ll C_3^{\omega(q_0)}L^{o(1)} U^{v/2-2} \notag\\
 &\hspace{18mm}\cdot
  \frac{(\br{u}_U\br{b-u}_U\br{w}_U\br{b-w}_U)^\sigma}
       {\br b_U^v\br{u-w}_U^\sigma}.                         \label{eq:double}
\end{align}
For $z=t_p/U$ the real part of the product of the
numerators in \eqref{eq:tri}, the second conjugated, is
\begin{align*}
   2+2\cos(bz)+\cos((u-w)z)
    -\cos(uz)-\cos((b-u)z)-\cos(wz)-\cos((b-w)z).
\end{align*}
If $A$ denotes the complex product multiplied by $v/4$,
the log modulus of the local expectation is at most
$g_p\Re(A-1)+O(g_p^2)$ for large $p$.
Apply \eqref{eq:cos}. The exponent of $U$ is
$(v-2)+v+v/2-4v/2=v/2-2$.
The denominator in the difference $u-w$ comes from
choosing the free factor twice.

\subsect{Integrating the two frequencies}
Define
\[
    a(x)=\frac{\br x_U^\sigma}{\br x},\quad
    W_b(u)=a(u)a(b-u),\qquad
    I(b)=\iint_{\R^2}\frac{W_b(u)W_b(w)}
                              {\br{u-w}_U^\sigma}\dd u\dd w.
\]
We have
\begin{equation}\label{eq:integral}
  \int_\R (1+1/|b|)^{\sqrt2}\frac{\min(1,|b|)^2 I(b)}
                                    {\br b_U^v}\dd b\ll \log^2(2U).
\end{equation}
In the kernel, take $\br x^{-\sigma}$ on $|x|\le U$
and add the constant $U^{-\sigma}$ everywhere for an
upper bound. The truncated part has $L^{3/2}$ norm
$O((\log(2U))^{2/3})$. By Young's inequality for
$L^{3/2}*L^{3/2}\subset L^3$ and H\"older's inequality,
\[
    I(b)\ll (\log(2U))^{2/3}\norm{W_b}_{3/2}^2
                         +U^{-2/3}\norm{W_b}_1^2 .
\]
We have $\norm{W_b}_{3/2}\le\norm{a}_3^2\ll(\log(2U))^{2/3}$
and $\norm{W_b}_1\le\norm{a}_2^2\ll U^{1/3}$.
This gives $I(b)\ll\log^2(2U)$ and proves \eqref{eq:integral}
up to $|b|=U$ since $v>1$ and $2-\sqrt2>-1$.
For $|b|>U$ one argument of $a$ has modulus at least $|b|/2$.
Thus
\[
 \norm{W_b}_{3/2}\ll \frac{U^\sigma}{|b|}\norm{a}_{3/2}
                  \ll\frac U{|b|},\qquad
 \norm{W_b}_1\ll\frac{U^{2\sigma}\log(2+|b|)}{|b|}.
\]
For the latter bound use $a(x)\le U^\sigma/\br x$ on
both factors. After integration the two terms together
cost $O(U^{-1/3}\log^2(2U))$.
This proves \eqref{eq:integral}.

Combining \eqref{eq:D}, \eqref{eq:aux}, \eqref{eq:double}
and \eqref{eq:integral}, with $\dd\xi=\dd b/U$, gives
\begin{equation}\label{eq:small}
 \int_\R (1+1/(U|\xi|))^{\sqrt2}
                  \EE\,v^j|\widehat G(\xi)|^2\dd\xi
       \ll C_3^{\omega(q_0)}L^{o(1)}U^{v/2-1}.
\end{equation}
For the tails use $\EE[v^j(3/2)^{2j}]\ll U^4$ by
the local product. For $|b|>L^{20}$ we have
$|\widehat G(\xi)|\ll(3/2)^j/|\xi|$ by \eqref{eq:G}.
For $|b|\le L^{20}$ the integral over $|u|>L^{60}$ in
\eqref{eq:aux}, including the prefactor, is
$\ll U(3/2)^j L^{-60}\min(1,|b|)$.
Both errors are admissible in \eqref{eq:small}.

\begin{proof}[Proof of Lemma~\ref{lem:zero}]
Take $z=\sqrt2$. On the large list one has
\begin{align*}
     \EE z^{-m}&\ll (L/U)^{2(1/z-1)}L^{o(1)},\\
     \EE z^m|\widehat\nu(\xi)|^2
             &\ll (L/U)^{z-2} L^{o(1)}
                       (1+1/(U|\xi|))^z\qquad(|\xi|\le L^{20}).
\end{align*}
Indeed in the second product the factor is
$1+g_p(\tfrac z2(1+\cos(\xi t_p))-1)$.
Use the calculation in \eqref{eq:cos} on $[2U,T]$.
For the remaining tail use $\EE z^m\ll L^{2(z-1)}$ and
the decay above. The lists with $j+m>\ell^2$ cost less
than every power of $L^{-1}$ by the factorial tail and
$\norm{G}_1\ll U(3/2)^j$. Otherwise the support of the
convolution has length $O(L)$. Cauchy's inequality on the
line and then in the lists with weight $v^j z^m$ gives,
by Plancherel, independence, \eqref{eq:small} and
$\EE v^{-j}\ll C_3^{\omega(q_0)}U^{2(1/v-1)}$,
\begin{align*}
    \EE\norm{\nu*G}_1
      &\ll C_2^{\omega(q_0)} L^{1/2+o(1)}
           (L/U)^{\sqrt2-2} U^{v/4+1/v-3/2}.
\end{align*}
The last exponent is $-5/12$, giving the result.
\end{proof}

%% file: ramp.tex
\section{Where the mass of the linear weight lies}\label{sec:ramp}

For squarefree $r$, $B_y(r)$ of \eqref{eq:window} is
$\mu(r)$ times the truncated von Mangoldt function
$\sum_{b\mid r}\mu(b)(y-\log b)_+$. For even moments of
sieve weights and their smoothings see Granville, Koukoulopoulos
and Maynard \cite[Theorems 1.3 and 1.6]{GKM}. Aquila
\cite[Theorem 1]{Aquila} treats fractional moments with a
sharp step. Myers \cite[abstract]{Myers} studies a linear weight
at the square root of the argument. The exponent
$\kappa=3/2-\sqrt2$ and a weighted Plancherel estimate for
triangular functions occur in Wakid's work on reflected primes
\cite[Proposition 4.1 and Lemma 5.1]{Wakid}.
Here the level is prescribed and we need to discard moduli
with even one sufficiently small prime. We first prove the
estimate for a list of independent occurrences.

\begin{lem}\label{lem:ramp}
On the split primes of a fixed quadratic field, up to fixed
exceptions, take independent choices of probabilities
$q_p=2/p+O(p^{-2})$. We may also take all primes with
$q_p=1/p+O(p^{-2})$. For $Y\ge2$ keep the choices with
$t_p\le2Y$ in a list $\cS$, and put
\[
           F(y)=\sum_{D\subset\cS}(-1)^{|D|}(y-t_D)_+ .
\]
For $1\le H\le Y$ and $|h|\le Y/2$,
\begin{align}
  \EE|F(Y)|&\ll1,\qquad
  \EE\left[|F(Y)|\ind_{\min_{p\in\cS}t_p\le H}\right]
                      \ll(H/Y)^\kappa,                              \label{eq:tiniest}\\
  \EE|F(Y+h)-F(Y)|&\ll ((1+|h|)/Y)^\kappa .                         \label{eq:continuity}
\end{align}
Here the minimum of the empty list is infinite.
\end{lem}

\begin{proof}
We first omit a fixed initial interval to have $q_p\le1/2$
and $t_p\ge1$. By Mertens' theorem and Chebyshev's bound,
\[
   \sum_{a<t_p\le b}q_p=\log(b/a)+O(1)\quad(1\le a\le b),
       \qquad \sum_{i<t_p\le i+1}t_p q_p\ll1.
\]
The empty list has probability $O(1/Y)$. A list reduced to
$p$ has probability $O(q_p/Y)$ and gives value at most
$t_p$. These cases cost $O(1)$ in the first estimate,
$O(H/Y)$ in the second and $O(|h|/Y)$ in the third.
For the last bound, a single prime contributes a nonzero
difference only for $t_p>Y-|h|\ge Y/2$.

Condition on the two smallest logarithms $s<u$ in the list.
Their four terms give the trapezoid
\[
  J(x)=x_+-(x-s)_+-(x-u)_+ +(x-s-u)_+ .
\]
For \eqref{eq:tiniest} put $D(x)=J(x)$ and $b=s$.
For \eqref{eq:continuity} take $D(x)=J(x+h)-J(x)$
and $b=\min(s,1+|h|)$. In both cases $\norm D_\infty\le b$.
Write $E$ for the remaining list. We claim
\begin{equation}\label{eq:third}
   \EE_E\left|\sum_{A\subset E}(-1)^{|A|}D(Y-t_A)\right|
                           \ll b (u/Y)^\kappa .
\end{equation}
For $u\ge Y/8$ this follows from $\EE 2^{|E|}\ll1$.

Otherwise $Y-x\ge Y/4$ on the support of $D$. Put
$K_0(x)=YD(x)/(Y-x)$ there, zero elsewhere, and
$G_E(x)=\sum_{A\subset E}(-1)^{|A|}K_0(x-t_A)$.
The empty set contributes zero to the sum in \eqref{eq:third}.
Insert $t_A=\sum_{p\in A}t_p$ to write that sum exactly as
\[
          -\frac1Y\sum_{p\in E} t_p G_{E\setminus\{p\}}(Y-t_p).
\]
In each term the remaining list has the law conditioned on the
absence of $p$. For positive upper bounds this conditioning
costs at most $1/(1-q_p)\le2$. Consequently the left side of
\eqref{eq:third} is
\begin{equation}\label{eq:mark}
   \ll\frac1Y\EE\sum_{|i|\le 2Y+2}\sup_{i\le x\le i+1}|G_E(x)|
                    \ll Y^{-1/2}\EE\norm{G_E}_{H^1(\R)}.
\end{equation}
Use the Sobolev inequality on each unit interval and then
Cauchy's inequality on the intervals.

We have $\norm{K_0}_2^2\ll b^2u$ and the total variation
of the second derivative measure is $O(1)$. Indeed $D$
is supported on at most two intervals of length $2u$, and
$J'$ has bounded variation, $\norm{J'}_1=2s$,
$\norm J_1=su$. In particular $|\widehat K_0(\xi)|\ll|\xi|^{-2}$
for $|\xi|\ge1$. Take $v=1/\sqrt2$. Then
\begin{align*}
 \EE\,v^{-|E|}&\ll(Y/u)^{1/v-1},\\
 \EE\left[v^{|E|}\prod_{p\in E}|1-e^{\ii\xi t_p}|^2\right]
    &\ll(Y/u)^{2v-1}(1+\log(2+|\xi|))^{C_4}.
\end{align*}
For the latter bound, the log of the product of expectations
is at most $(2v-1)\sum q_p-2v\sum q_p\cos(\xi t_p)$
on $u<t_p\le2Y$. Up to
$M=C_5(1+\log(2+|\xi|))^2$ the cosine sum costs
$O(1+\log M)$ in absolute value. Above $M$ use the prime
number theorem with remainder as in \eqref{eq:cos}.
The error is $O((1+|\xi|)(1+M)^{C_6}e^{-c\sqrt M})=O(1)$
with $C_5$ sufficiently large. The resulting integral of
$\cos(\xi t)/t$ is bounded below, by its sign up to
$1/|\xi|$ and integration by parts above.
Plancherel and Cauchy's inequality therefore give
\[
         \EE\norm{G_E}_{H^1}
           \ll b\sqrt u (Y/u)^{(1/v+2v-2)/2}.
\]
For high frequencies the remaining integral converges
by the bound on $\widehat K_0$, since $b,u\ge1$.
This proves \eqref{eq:third} by \eqref{eq:mark}.

The probability that the first two primes are $p,p'$,
with logarithms $s,u$, is $O(q_p q_{p'}/u)$. The inner sum
of $q_p s$ up to $u$ is $O(u)$, or $O(\min(u,H))$
for the second estimate. For the last estimate, with
$H'=1+|h|$,
\[
          \sum_{t_p<u} q_p\min(t_p,H')
           \ll \min(u,H')(1+\log^+(u/H')).
\]
Summing \eqref{eq:third} over dyadic ranges of $u$ proves the
lemma since $0<\kappa<1$. To restore any fixed small primes,
expand their choices as bounded translations. In the
continuity estimate for $|h|>Y/4$ use the unrestricted
first moment at both arguments, so the smaller translations
in the remaining case stay within the stated range for
large $Y$. Bounded $Y$ is covered by increasing the constant. If an imposed
prime gives the event in the second estimate, pair its two
terms by \eqref{eq:continuity}. Extra primes above a translated
threshold do not enter the sum. This also proves the same
bounds with any fixed initial set of imposed primes.
\end{proof}

\subsect{Prime powers in the root modulus}
In the local model of \eqref{eq:basis}, let $s_0$ consist of the
prime powers in $r$ at primes $p\le e^{2U}$, and write
$P^-(t)$ for the least prime divisor, $P^-(1)=\infty$.
Then for $1\le H\le 2U$
\begin{equation}\label{eq:smallprime}
     \EE|B_{2U}(s_0)|\ll_P1,\qquad
     \EE\left[|B_{2U}(s_0)|\ind_{P^-(s_0)\le e^H}\right]
                       \ll_P (H/U)^\kappa .
\end{equation}
To see this put $e=s_0/\rad(s_0)$ and let $\cS$ be
the primes of $s_0$. Then exactly
\[
 B_y(s_0)=\mu(\rad(s_0))
       \sum_{D\subset\cS}(-1)^{|D|}(y-\log e-t_D)_+ .
\]
Indeed $\mu(s_0/b)\ne0$ requires $e\mid b$. By \eqref{eq:local}
and the fixed-place tails,
$\EE[e^{1/4}C_7^{\omega(e)}]\ll_{P,C_7}1$ for each fixed $C_7$,
and $\EE[\tau(s_0)e^{1/4}]\ll_P U^{O(1)}$.
These are Euler products, with the contributions above valuation
one bounded by $O_{P,C_7}(p^{-7/4})$.
Thus $\log e>U/4$ is negligible. Conditional on $e$ and the
fixed places, the primes of $e$ are imposed and the remaining
good split primes are independent with occurrence probabilities
$2/p+O(p^{-2})$. Removing primes of $e$ from an independent
list for positive bounds costs at most $C_8^{\omega(e)}$
by conditioning on their absence. Expand the imposed primes.
Every threshold after translation is at least $3U/2-O_P(1)$.
Apply Lemma~\ref{lem:ramp}, using \eqref{eq:continuity}
for a pair of terms if the small prime is imposed and $H<U/2$.
For $H\ge U/2$ use the unrestricted estimate.
We may add unused independent primes above $2U$ in logarithm.
Averaging over $e$ proves \eqref{eq:smallprime}.

%% file: spread.tex
\section{From a long interval of logarithms to a fixed one}\label{sec:spread}

In \eqref{eq:mass} we would like to replace $\psi_U$ by
\[
                 \psi_*(x)=\psi(x-U-\log K),\qquad K=L^\beta.
\]
Then $r\asymp X/K$ and a root of $P$ modulo $r$ gives a
progression of length $O(K)$ in the sum. One can try to make
the replacement by exchanging the prime factors with $t_p>2U$
between $r$ and $d$. Such a prime changes only a sign in
$B_{2U}(r)$. But there may be too few of these primes to
reach a window of fixed length. We shall also use primes in
a range below $U$ where \eqref{eq:smallprime} allows us
to start with all occurrences in $d$.

\subsect{Two uses of the same primes}
Write $\rate(t)=1-t+t\log t$ for $0<t<1$.
Choose $0<a_0<b_0<\eta$, with $s=b_0-a_0$ so close
to $\eta$ that
\begin{gather}
     (1-\eta)\log4+s\entr(\theta)>1,                         \label{eq:many}\\
     \eta<\log4-1+s\{\entr(\theta)-\theta\log4\}.             \label{eq:width}
\end{gather}
Indeed at $s=\eta$ both conditions reduce to
$\eta<\etastar$, since $\theta\log4=\log4-1$.
Choose
\begin{equation}\label{eq:beta}
 s\rate(\upsilon)<\beta<
    (1-\theta s)\log4-1-\eta+s-s\rate(\theta),\qquad
                   Y_0=X/K,\qquad Y=XK .
\end{equation}
This open interval is nonempty by \eqref{eq:width} and
$\rate(\theta)+\rate(\upsilon)=1-\entr(\theta)$.
We fix all these parameters before letting $X$ grow.

Let $\cB$ be the set of good split primes with
$L^{a_0}<t_p\le L^{b_0}$ and put $j(v)=\#\{p\in\cB:p\mid v\}$.
With fixed $0<\epsilon<1$ and $H=\epsilon U$, write
\begin{align}
  D_t(v)&=L^{s(1-t)}t^{j(v)}
      \ind_{|j(v)-ts\ell|\le\ell^{2/3}}\quad
                          (t=\theta,\upsilon),              \label{eq:Dband}\\
 V_0(r)&=H L^{-s}D_\theta(r)
    \ind_{p\nmid r\ \text{for all }p\le e^H,\ p\notin\cB}. \label{eq:V}
\end{align}
We allocate a prime in $\cB$ to $r$ with probability
$\theta$, to $d$ with probability $\upsilon$.
For $j$ such primes a typical allocation has mass
$\exp(-j\entr(\theta)+o(j))$. Condition \eqref{eq:many}
will allow us to change the window. More primes go
to $d$ because we can still exchange them when comparing
two quotients on the same progression. This second exchange
uses the upper bound in \eqref{eq:beta}.

\begin{prop}\label{prop:progressions}
Let $l(n,r,d)$ be a fixed periodic function in the three
integer variables and $F$ a fixed smooth function of compact
support in $(0,\infty)^2$. Write $d=P(n)/r$ inside the sum.
Then
\begin{equation}\label{eq:progressions}
 \sum_{r\ge1} V_0(r)
 \sum_{\substack{z\bmod r\\ P(z)\equiv0\bmod r}}
  \left|\sum_{\substack{n\in I\\ n\equiv z\bmod r}}
           F(n/X,r/Y_0)\,l(n,r,d)D_\upsilon(d)f(d)\right|=o(X).
\end{equation}
\end{prop}

Sections~\ref{sec:weighted}--\ref{sec:common} prove this
proposition. We use it now to finish the overlap estimate.

\begin{proof}[Proof of Proposition~\ref{prop:overlap} given
Proposition~\ref{prop:progressions}]
By Lemma~\ref{lem:zero} it remains to estimate \eqref{eq:mass}.
Write $s_0$ as in \eqref{eq:smallprime}. Since
$B_{2U}(r)=\mu(r/s_0)B_{2U}(s_0)$,
we may restrict to
\[
                P^-(r)>e^H,\qquad \tau(s_0)\le M
\]
at a cost $O_P(X\epsilon^\kappa)+O_{P,\epsilon}(X/M)+o(X)$,
for fixed $M\ge1$. Indeed the first error follows from
\eqref{eq:smallprime}, \eqref{eq:volume} and $\norm{\psi_U}_1=1$.
For the second, the absence condition has probability
$O_P(1/H)$ by \eqref{eq:local} and Mertens' theorem in the
split primes. On $H<t_p\le2U$ the second moment of the
divisor count is $O_\epsilon(1)$ by the Euler product.
Use $|B_{2U}(s_0)|\le 2U\tau(s_0)$. We may ignore squares
in $P(n)$ at primes in $\cB$ and at $2U<t_p\le T$.
Indeed the progression bound for $p^2\mid P(n)$ costs
$O_P(X\exp(-L^{a_0})+e^T)$ in total, before inserting
multiplicities by \eqref{eq:mom} and Cauchy's inequality.

Remove all primes of $\cB$ from $r$ to give $r'$.
Let $s'_0$ be the part of $r'$ supported on $p\le e^{2U}$.
Put
\[
   G(r)=(-1)^{j(r)}B_{2U}(r')
                \ind_{P^-(r')>e^H}\ind_{\tau(s'_0)\le M}.
\]
As $\cB$ lies below $e^H$, our summand now has the form
$f(d)G(r)\ind_{j(r)=0}\psi_U(x)$.

\subsect{Redistribution before changing the window}
All $j=j(d)+j(r)$ primes of the band in $P(n)$ are simple.
Keep the other primes fixed. In the $2^j$ assignments of
these primes the factor $f(d)G(r)$ is constant. In particular,
if $f(d)$ vanishes in one assignment it vanishes in all.
The condition $j(r)=0$ holds on just one assignment.
Therefore we may replace
\begin{equation}\label{eq:half}
                  \ind_{j(r)=0}\quad\text{by}\quad
                              \theta^{j(r)}\upsilon^{j(d)}
\end{equation}
since the new weights have sum one. This replacement is
valid if we can pay for moving the argument of $\psi_U$. Restrict
to $j\le\ell^2$, at negligible cost by \eqref{eq:mom}.
The shift is at most $\ell^2 L^{b_0}=o(U)$ and the derivative
is $O(U^{-2})$. Count each group at the assignment $j(r)=0$.
There $|G|\le2UM$ and $r$ has no prime below $e^H$.
By \eqref{eq:volume}, on an interval of length $O(U)$
the total error is
\[
                \ll_P X U\frac{2UM}H
                         \frac{\ell^2 L^{b_0}}{U^2}+o(X)=o(X).
\]

\subsect{Using both ranges}
After \eqref{eq:half}, the weight $f(d)G(r)$ is invariant
on exchanging both the $j$ primes and the $m$ primes of
$P(n)$ with $2U<t_p\le T$. For the latter the compensating
sign comes from $\mu(r'/s'_0)$. Bound $|G|$ by $2UM$
times the required absence outside $\cB$, which has
probability $O_P(L^s/H)$. In the model of
Section~\ref{sec:bases}, conditional on the positions,
the average of the right side of \eqref{eq:half} over the
equiprobable assignments is $2^{-j}$. Its full expectation
is $\asymp L^{-s}$ by \eqref{eq:single}. We can condition on
the absence of multiple occurrences within both ranges, which
changes the individual probabilities by $O(p^{-2})$.
After normalizing by the average of $2^{-j}$ the occurrences
are independent, with probabilities
\begin{equation}\label{eq:tilt}
            2/p+O(p^{-2})\quad(p\in\cB),\qquad
            4/p+O(p^{-2})\quad(2U<t_p\le T,\ \chi(p)=1).
\end{equation}
Indeed a probability $g$ on the first range becomes $g/(2-g)$.
Inert primes do not occur.

Write $\nu_\theta$ for the distribution of the sum of
the logarithms among the $j$ positions selected independently
with probability $\theta$. Let $\nu_{1/2}$ be the analogous
law for the $m$ positions selected with probability $1/2$.
Put $\nu=\nu_\theta*\nu_{1/2}$ and $D_*=\psi_U-\psi_*$.
Apply \eqref{eq:charge} with $F_D(x)=
\theta^{j(r)}\upsilon^{j(d)} D_*(x)$ and $A_D=|F_D|$.
The group average is $2^{-j}(\nu*D_*)$ since the observed
assignment before weighting is uniform. Thus the change
of window costs at most
\[
           O_{P,\epsilon,M}(X\EE\norm{\nu*D_*}_1)+o(X)
\]
with expectation under \eqref{eq:tilt}. This uses
$U(L^s/H)L^{-s}=1/\epsilon$.

\subsect{Keeping the typical counts before squaring}
The means of $j,m$ are respectively $s\ell+o(1)$ and
$2(1-\eta)\ell+O(\log\ell)$, with variances $O(\ell)$.
Restrict to sizes within $\ell^{2/3}$ of their means.
In $\nu_\theta$ keep only choices of $q$ positions with
$|q-\theta j|\le\ell^{2/3}$, without renormalizing,
and call this submeasure $\nu_\theta^\circ$.
These changes cost $o(1)$ in the expected norm by
Chebyshev's inequality, the binomial variance and
$\norm{D_*}_1\le2$. For the list $\cB_*$ of the $j$ observed
positions in $\cB$ under \eqref{eq:tilt}, put
\[
 \Pi(z,\xi)=\prod_{p\in\cB_*}
             (1+z e^{-\ii\xi t_p})=\sum_q P_q(\xi)z^q,
                  \qquad R=\sqrt{\theta/\upsilon},
\]
where $P_q$ denotes the coefficient at index $q$. Let $\langle\cdot\rangle_\phi$ denote normalized integration
on $0\le\phi\le2\pi$. Cauchy's inequality and Parseval give
\begin{align}
 |\widehat{\nu_\theta^\circ}(\xi)|^2
  &=\left|\sum_{q\ \mathrm{retained}}
                     \theta^q\upsilon^{j-q} P_q(\xi)\right|^2
                                                        \nonumber\\
  &\le L^{o(1)}e^{-j\entr(\theta)}
     \left\langle\frac{|\Pi(R e^{\ii\phi},\xi)|^2}
                             {(1+R^2)^j}\right\rangle_\phi .
                                                        \label{eq:biased}
\end{align}
Indeed each term in the first factor of Cauchy's inequality
costs
\[
   \theta^{2q}\upsilon^{2(j-q)}R^{-2q}(1+R^2)^j
      =\theta^q\upsilon^{j-q}
      \le \exp(-j\entr(\theta)+O(\ell^{2/3})).
\]
There are $O(\ell)$ terms. The choice of radius recovers
the exponent $\entr(\theta)$.

As $D_*$ has integral zero and $\log K=o(U)$,
\[
 |\widehat D_*(\xi)|\ll_N \min(1,U|\xi|)(1+|\xi|)^{-N}.
\]
For $|\xi|\le L^{20}$ we have, uniformly in $\phi$,
\begin{equation}\label{eq:tworanges}
 \EE\left[2^m|\widehat\nu_{1/2}(\xi)|^2
             \frac{|\Pi(R e^{\ii\phi},\xi)|^2}{(1+R^2)^j}\right]
       \ll \left(1+\frac1{U|\xi|}\right)^2
            \min\left(L^s,1+\frac1{L^{a_0}|\xi|}\right).
\end{equation}
In this positive majorant we dropped the count restrictions.
Each local expectation is one plus the occurrence probability
times $\cos(\xi t_p)$ in the upper range and times
$2\sqrt{\theta\upsilon}\cos(\xi t_p-\phi)$ in $\cB$.
As in \eqref{eq:cos}, the prime number theorem gives the
integrals of $2\cos(\xi t)/t$ on $[2U,T]$ and
$2\sqrt{\theta\upsilon}\cos(\xi t-\phi)/t$
on $[L^{a_0},L^{b_0}]$ as an upper bound for the logarithm,
up to $O(1)$. Split at $1/|\xi|$ and use
$2\sqrt{\theta\upsilon}\le1$. After multiplication by
$|\widehat D_*|^2$ the integral in \eqref{eq:tworanges}
is bounded. On $[0,L^{-b_0}]$ the last factor costs
$O(L^{s-b_0})$ in integral, and on $[L^{-b_0},1]$ it costs
$O(1+\ell L^{-a_0})$. The tail above $L^{20}$ is negligible
since $\EE 2^{m+j}\le L^{O(1)}$.

For the retained sizes the convolution is supported in
an interval of length $O(L)$. Cauchy's inequality on the
line, Plancherel, \eqref{eq:biased} and \eqref{eq:tworanges}
give
\[
      \EE\norm{\nu*D_*}_1
         \ll o(1)+L^{(1-(1-\eta)\log4-s\entr(\theta))/2+o(1)}.
\]
By \eqref{eq:many} this justifies the change of window.

\subsect{At the fixed window}
Under \eqref{eq:tilt} and the new assignments the counts
$j(r),j(d)$ have means $\theta s\ell+o(1),\upsilon s\ell+o(1)$
and variances $O(\ell)$. We may impose both
count restrictions of \eqref{eq:Dband} with error $o(X)$
by \eqref{eq:volume} and the preceding positive majorant
with $\norm{\psi_*}_1=1$. The weight now equals
\[
       D_\upsilon(d)f(d)V_0(r)v(r),\qquad v(r)=G(r)/H,\qquad
                                     |v(r)|\le 2M/\epsilon.
\]
We can restore squares in the two ranges at negligible cost.
Replacing $H_n$ by $\sqrt A\, n$ in the argument of $\psi_*$
costs $o(X)$ by \eqref{eq:mom}. The resulting test is
$\psi(\log(\sqrt A (n/X)/(r/Y_0)))$ with $n\in I$,
so we can insert a smooth compact cutoff identically one
on the relevant set. Proposition~\ref{prop:progressions}
bounds the resulting sum by $o_{\epsilon,M}(X)$ after
taking the absolute value on each progression. Let $M$
tend to infinity, then $\epsilon$ to zero.
\end{proof}

%% file: weighted.tex
\section{The second moment on the progressions}\label{sec:weighted}

The progression estimate of \cite[Theorem 1.4]{Roots} would
suffice for a fixed periodic weight alone. Here a single
list of primes enters both $V_0(r)$ and $D_\upsilon(d)$, and
$V_0$ includes a sieve condition on $r$. We give the
argument for these weights, specifying the changes needed
in the angular estimate and in the two averages on pairs.

\subsect{Positive bounds}
In the local law of a column, $\sum_{p\in\cB}2/p=s\ell+o(1)$.
For $t=\theta,\upsilon$, weighting by $t^j$ before the
count restriction gives mass $(1+o(1))L^{-s(1-t)}$.
Indeed each probability $g$ of occurrence gives a factor
$1-(1-t)g$ in the mass and probability $tg/(1-(1-t)g)$
after normalization. The mean count becomes $ts\ell+o(1)$
and the variance is $O(\ell)$. Consequently
\begin{equation}\label{eq:Dlaw}
 \EE D_t=1+o(1),\qquad \norm{D_t}_\infty\le L^{s\rate(t)+o(1)},\qquad
                  \EE D_t^2\le L^{s\rate(t)+o(1)} .
\end{equation}
For $n'=n+kr$, $0<k\ll K$, let $e=P(n')/r$.
On a basis \eqref{eq:basis}, the vectors for $d,Ar,e$
are $v,z,v+kz$. They are pairwise distinct in projective
space at $p\in\cB$, as $p>k$. The three occurrence lists
there have joint law within $O(\sum_{p\in\cB}p^{-2})$ in
total variation of the product of their marginal laws.
Indeed the intersection of any two events costs $O(p^{-2})$.
The same reasoning applies to a pair of columns of determinant
$k$ in \eqref{eq:matrix}.

Outside $\cB$ the absence in \eqref{eq:V} has probability
$O_P(L^s/H)$. Section~\ref{sec:bases} thus gives, on any
fixed compact ranges of $r/Y_0,n/X$ in $(0,\infty)$,
\begin{align}
  \sum_{r\asymp Y_0}\rho(r)V_0(r)&\ll_P Y_0,                  \label{eq:vr}\\
  \sum_{r\asymp Y_0}\sum_{\substack{n\in I\\r\mid P(n)}}
             V_0(r) D_\upsilon(d)&\ll_P |I|+O_N(X L^{-N}).           \label{eq:vd}
\end{align}
In \eqref{eq:vr} use a full interval of $n$ of length $X$
with $\gg K$ representatives per root and omit $D_\upsilon(d)$.
The total mass of $V_0(r)D_\upsilon(d)D_\upsilon(e)$ for each such $k$
is $O_P(X)$, and of $V_0(r)D_\upsilon(d)^2$ is
$O_P(X L^{s\rate(\upsilon)+o(1)})$. These bounds also hold with
$V_0$ replaced by one.

We may take $f=\lambda$. To recover $\mu$, exclude prime
squares at $p\le R$ in the periodic weight, for large fixed
$R$. The weighted mass in \eqref{eq:vd} with $p^2\mid d$
for some $p>R$ is $\ll_P X/R+o(X)$. Up to $e^H$ use the
lifts in \eqref{eq:local}. At $p\notin\cB$ the conditional
probability of a square given nonvanishing of the other
column modulo $p$ is still $O_P(p^{-2})$.
In $\cB$ the sum of the probabilities absorbs any power of $L$.
Above $e^H$ use the square estimate at the end of
\cite[Section 5]{Roots} with the pointwise bounds on the weights.
Equivalently, for $p\le X^{2/3}$ count in progressions
modulo $p^2$, and for larger $p$ use the norm equation in
Section~\ref{sec:two}, inserting divisor counts by
\eqref{eq:mom} and Cauchy's inequality.

\subsect{Two steps in the second moment}
By \eqref{eq:vd}, rounding the endpoints of $I$ and smoothing
on a fixed mesh of size $\epsilon' X$ costs
$O(\epsilon' X)+o(X)$ in \eqref{eq:progressions}.
There are finitely many intervals at fixed mesh.
Absorb the smoothing into $F$, put
$W_1(v)=\lambda(v)D_\upsilon(v)$ and write
\[
  \cS(V)=\sum_r V(r)\!\!
  \sum_{\substack{z\bmod r\\ P(z)\equiv0\bmod r}}
  \left|\sum_{\substack{n>0\\ n\equiv z\bmod r}}
      F(n/X,r/Y_0)l(n,r,d)W_1(d)\right|^2 .
\]
By \eqref{eq:vr} and Cauchy's inequality, it suffices to
prove $\cS(V_0)=o(XK)$. We first show
\begin{equation}\label{eq:sone}
                        \cS(1)=o(XK)
\end{equation}
by an angular argument. We will then compare a majorant
of $V_0$ with its mean on the common modulus of two terms.

In each square the diagonal costs $o(XK)$ by \eqref{eq:beta}
and \eqref{eq:Dlaw}. Treat the terms with $n'>n$,
the others being conjugate. For $n'=n+kr$ we have
$k\ll K$, and may insert a smooth cutoff to $k\ge c_0K$
equal to one above $2c_0K$, at cost $O(c_0 XK)$
by the positive bound per shift. Here $c_0>0$ is fixed
and will tend to zero.

\subsect{Changing the two norms}
We need the residue that records a pair of vectors on a
progression. We recall \cite[Lemma 3.1]{Roots}.
On all the forms of Section~\ref{sec:bases}, pairs of primitive
vectors $v,w$ with $\det(v,w)=k>0$, modulo simultaneous
proper automorphisms, with
$d=Q(v),e=Q(w),M=[v,w]_Q$ positive, correspond bijectively
to the data
\begin{align}
 d,e,M&\in\Z_{>0},\quad M^2=4de+k^2\Delta,\quad
                       b\in(\Z/k\Z)^\times,\nonumber\\
 T_b&=(M-2bd)/k\in\Z,\qquad
             E_b=(e-bM+b^2d)/k^2\in\Z.                     \label{eq:orb}
\end{align}
Indeed $w\equiv bv\bmod k$ and the form in the basis
$v,(w-bv)/k$ is $[d,T_b,E_b]$, where the entries are
the coefficients of $x^2,xy,y^2$. Choosing another lift
of $b$ changes the basis by an integral shear. The converse
uses $(1,0),(b,k)$ for this form.

Suppose $s_1$ is a positive rational unit at the primes
dividing $k$, and $s_1d,e/s_1$ are integral. Then
\begin{equation}\label{eq:move}
             (s_1 d,e/s_1,M,b/s_1\bmod k)
\end{equation}
are admissible. Use a lift of the new residue congruent to
$b/s_1$ modulo $k^2$ in \eqref{eq:orb}. This operation may
change the proper class of the form. We shall always make it
in sums over all classes.

At $b=1$ the conditions
\begin{equation}\label{eq:recover}
              n=(T_1-B)/(2A)\in\Z,\qquad r=E_1/A\in\Z
\end{equation}
give exactly the pairs on the progressions after imposing the
size conditions. Indeed $w=v+kz$ in \eqref{eq:basis},
$P(n)=dr$, $P(n+kr)=er$. In real coordinates we use
\begin{equation}\label{eq:coords}
 \frac nX=\frac{M/Y-2d/Y}{2A(k/K)}-\frac B{2AX},\qquad
 \frac r{Y_0}=\frac{d/Y+e/Y-M/Y}{A(k/K)^2}.
\end{equation}
The test also uses $(n+kr)/X=n/X+(k/K)(r/Y_0)$.
With the fixed shift cutoff the support in
$d/Y,e/Y,M/Y,k/K$ lies in a fixed positive compact set.
We may include a smooth cutoff to a slightly larger such
set when using the formulae off the progressions.

In \eqref{eq:move} with $s_1\equiv1\bmod k q_*$,
where $q_*$ is a fixed multiple of $2A$ times the period
of $l$, the residue remains one. For $w_1=(s_1-1)/k$,
\begin{equation}\label{eq:common}
        T'_1=T_1-2w_1d,\qquad A r'=s_1^{-1}Q(z-w_1v).
\end{equation}
To check this, insert $e=d+kT_1+k^2 E_1$ in the expression
for $E'_1$. In particular \eqref{eq:recover} and all
periodic data are preserved. Formula \eqref{eq:common}
will allow us to compare the sieving conditions on two
different common moduli.

%% file: angles.tex
\section{Angular sums with a weight on one range of primes}\label{sec:angles}

We prove the version of \cite[Proposition 12.1]{Roots} needed
for \eqref{eq:sone}. The two weights here give each prime
in $\cB$ a fraction $\upsilon$ of its original weight on each column,
before normalization. The cost of the diagonal
in \eqref{eq:Dlaw} explains the lower bound on $\beta$
in \eqref{eq:beta}.

\begin{prop}\label{prop:pair}
On the orbits of \eqref{eq:orb} for any fixed $Q$, let $k$
vary and impose any condition on $v,w$ modulo a fixed integer
invariant under simultaneous proper automorphisms. For a fixed
smooth function $\Phi$ compactly supported in $(0,\infty)^4$,
\begin{equation}\label{eq:pairs}
  \sum_{v,w} W_1(d)\overline{W_1(e)}
          \Phi(d/Y,e/Y,M/Y,k/K)=o(KY).
\end{equation}
\end{prop}

Let $\OO$ be the ring of integers of the quadratic field
$\mathbb Q(\sqrt\Delta)$, with positive real or positive
imaginary square root. For $z$ of positive norm $\NN z$ use
\[
  \ang(z)=\arg z\quad(\Delta<0),\qquad
  \ang(z)=\tfrac12\log(z/\bar z)\quad(\Delta>0).
\]
In the real case take totally positive generators and units.
Write $P_m$ for the period of units congruent to one modulo
$m\OO$, taking $2\pi$ for the trivial group in the imaginary
case. Let $P_1$ use all units with the same sign condition.
Write $\mathrm e(t)=\exp(2\pi\ii t)$.

\begin{lem}\label{lem:angular}
Take $m$ fixed, $Z\asymp Y$, $1\le u_0\le 2$. Sum over
primitive $z\in\OO$ (coprime coordinates) in one specified
residue modulo $m\OO$, one half-open period of length $P_m$
and $Z<\NN z\le u_0 Z$, with the sign convention above.
For each fixed $C_2>0$,
\begin{equation}\label{eq:angular}
      \sum_{|h|\le C_2X}\left|\sum_z W_1(\NN z)
                    \mathrm e(h\ang(z)/P_m)\right|^2=o(Y^2).
\end{equation}
\end{lem}

\begin{proof}
We adapt the three ranges in \cite[Sections 10--11]{Roots}.
This is the method of Matom\"aki and Radziwi\l\l\
\cite[Section 5 and Lemma 12]{MR} with angles in place
of short intervals. See also J\"arviniemi and Ter\"av\"ainen
\cite[Theorem 2.1 and Lemmas 2.2, 3.2]{JT} for Gaussian integers.

\subsect{Characters}
Use $\omega$ for an extension of $\mathrm e(\ang(z)/P_1)$
from narrow principal ideals to fractional ideals. With
$g=P_m/P_1$ write $h=h_0+gj$, $0\le h_0<g$.
For fixed $h_0$ the ideal characters needed are
\[
                \Psi_h=\Omega_{h_0}\chi_0\omega^j ,
\]
where $\Omega_{h_0}$ extends $\mathrm e(h_0\ang(z)/P_m)$ from
the principal narrow ray subgroup modulo $m\OO$ to ideals
prime to $m$, and $\chi_0$ runs over narrow ray class
characters. Take $\Omega_{h_0}=1$ for $h_0=0$.
The extensions exist by taking roots in the circle.

As in \cite[Section 10]{Roots}, fix the part $\rb$ of
$(z)=\rb\ra$ above primes of $m$, with $d_0=\NN\rb$.
Each of $\rb,\ra$ is primitive, meaning indivisible by any
rational prime as an ideal. On each ray class of $\ra$
the sum of generator phases is $\Omega_{h_0}(\ra)\omega^j(\ra)$
times a bounded constant. Multiplication by a generator
congruent to one at the modulus gives the bijection even
for nonunit residues. Expand the constants in $\chi_0$,
using their uniform bounds before summing the squares.
The factor $\rb$ contributes $\lambda(d_0)$ and leaves
$D_\upsilon$ unchanged. To represent the ideals $\ra$ geometrically,
split into ordinary narrow classes and multiply by a fixed
integral ideal $\rr$ in the inverse class. A generator
of $\ra\rr$ in one period $P_1$ lies in the lattice $\rr$,
with primitive coordinates for primitive $\ra$.
Its norm divided by $\NN\rr$ is an integral form of field
discriminant. Its phase for frequency $j$ agrees with
$\omega^j(\ra)$ up to a constant on the class.

\subsect{A mean square}
For primitive ideals $\ra$ of norm in $(V,2V]$ with
$X^{4/5}\le V\le X^{6/5}$ and $|a_\ra|\le D_\upsilon(\NN\ra)$,
on any interval $\cI$ of $J_1\ge1$ consecutive integers
with $V/J_1\le L^{C_3}$, $C_3$ fixed, we have
\begin{equation}\label{eq:mean}
 \sum_{j\in\cI}\left|\sum_\ra a_\ra\omega^j(\ra)\right|^2
               \ll V^2+J_1 V L^{s\rate(\upsilon)+o(1)} .
\end{equation}
The two terms have different uses. The second follows from
$\sum_{\NN\ra\le2V}D_\upsilon(\NN\ra)^2\ll V L^{s\rate(\upsilon)+o(1)}$.
For this upper bound count all integral ideals. For a split
prime, divisibility of the norm by $p$ means divisibility
by at least one of the two prime ideals above $p$.
Counting multiples gives local proportion $2/p-1/p^2$
in the main term. Indeed the ideal count to $t$ is
$c t+O(\sqrt t+1)$ for a field constant $c$, by lattice
counting. Bonferroni truncation after $\lfloor\ell^2\rfloor$
places, as in Section~\ref{sec:bases}, costs $X^{o(1)}$
terms, and \eqref{eq:Dlaw} applies. This proves the
ideal bound. It also gives \eqref{eq:mean} for $J_1\ge V$
by the ordinary large sieve bound
\begin{equation}\label{eq:ordinary}
   \sum_{j\in\cI}\left|\sum_\ra a_\ra\omega^j(\ra)\right|^2
                       \ll (V+J_1)\sum_\ra |a_\ra|^2
\end{equation}
for primitive ideals up to norm $2V$, by angular spacing
$\gg1/V$ on each lattice \cite[proof of Lemma 10.2]{Roots}.

For $J_1<V$, absorb the center frequency into the coefficients.
The Fourier coefficients of an interval of length $1/(4J_1)$
on the unit circle have modulus $\gg1/J_1$ on this block.
Integrating the square of the moving interval sum thus bounds
the left side of \eqref{eq:mean} by $O(J_1)$ times the sum
of $|a_\ra a_{\ra'}|$ for pairs within normalized angular
distance $1/(4J_1)$, on each lattice. Coincident rays cost
the second term. Other pairs have nonzero determinant of
absolute value $O(V/J_1)$ after bounded unit returns.
For each determinant \eqref{eq:matrix} and the two lists
on $\cB$ give $O(V)$ before the factor $J_1$, since the
determinant is a unit at every prime of $\cB$. This gives
the first term.

More precisely, we may multiply $V^2$ in \eqref{eq:mean}
by the relative length of a restriction to an interval on
the first norm, up to $O_N(V^2 L^{-N})$ by the grid of
Section~\ref{sec:bases}. For a square of a split prime
from a range disjoint from $\cB$ with $t_p\le T$, we may
use the factor $O(\sum p^{-2})$ on that range, by the
primitive first column, even at primes dividing the
determinant. For absence of primes from such a range use
the product of the absence probabilities on that column.
These assertions concern the first term alone.

For $d_0\le X^{1/20}$ use \eqref{eq:mean} with $V=Z/d_0$
and a block of length comparable to $X$. The Euclidean
norm on the frequencies is
\[
            \ll Y/d_0+\sqrt{XY/d_0}\,L^{s\rate(\upsilon)/2+o(1)} .
\]
The sum of $d_0^{-1/2}$ over $\rb$ converges. For larger
$d_0$ use \eqref{eq:ordinary} with the pointwise bound
on $D_\upsilon$ and the convergence at exponent $1/4$. Thus we
can truncate $d_0$ at any large fixed bound with arbitrarily
small relative cost in norm, since $\beta>s\rate(\upsilon)$.
We now have $V\asymp Y$ and $|j|\le V$ for large $X$ since
$K\to\infty$.

\subsect{The principal character}
For $h=0,\chi_0=1$ impose the count by extracting coefficients
of $z^{j(t)}$ on $|z|=1$, with $j(t)$ as in \eqref{eq:Dband}.
The series of $\lambda(t)z^{j(t)}$ for norms $t$ of primitive
ideals prime to $m$ is the reciprocal of the Dedekind zeta
function times a correction. Outside $\cB$ the correction
has absolutely convergent Euler product at $3/4$, since
the linear terms agree away from the fixed primes.
On $\cB$ the absolute coefficient sum with exponent
$\sigma=1-\ell^3/L$ is $L^{O(1)}$, as
$p^{1-\sigma}\le\exp(\ell^3 L^{b_0-1})$. Thus correction
indices above $\sqrt V$ cost
$O(L^{O(1)}\exp(-c_1\ell^3))$ in harmonic norm for some
$c_1>0$. Below this use the fixed field prime number theorem
in M\"obius form to arbitrary logarithmic precision as in
\cite[Section 9]{Roots}. The sum is $o(V)$ even after
the normalization and sum over counts in \eqref{eq:Dband}.

\subsect{Removing a prime}
For each nonprincipal character use the three ranges
of split prime ideals with $p=\NN\rp$ and
\[
  \ell^{3/10}<t_p\le\ell^{6/10},\qquad
  \ell^2<t_p\le\ell^3,\qquad
              L/\ell^{12}<t_p\le L/\ell^9.
\]
Each avoids $\cB$ and the fixed primes for large $X$ and
has divergent harmonic mass. Split each into intervals
of logarithmic length $\ell^{-10}$, allowing a shorter
last interval. Denote the lower endpoint in norm by $D'$.
For range $i$ let $w_i$ count distinct prime ideal divisors
in it. Use the two sums
\[
 P_{D'}(j)=\sum_{\rp\ \mathrm{in\ interval}}\Psi_h(\rp),
 \quad
 R_{D'}(j)=-\sum_{V/D'<\NN\ra\le u_0 V/D'}
         \frac{W_1(\NN\ra)\Psi_h(\ra)}{1+w_i(\ra)},
\]
where $\ra$ is primitive and prime to $m$.
By Ramar\'e's identity the original ideal sum equals
$\sum_{D'}P_{D'}(j)R_{D'}(j)$ up to $o(V)$ in Euclidean
norm on the frequencies, separately for each range.
Here $D_\upsilon$ stays unchanged on removal. Indeed on a primitive
product with multiplicity one at $p$ the denominator is
the number of possible removals. For a repeated prime
the reciprocal is at most the reciprocal of that number.
Thus on primitive products the error coefficients are
bounded by $O(D_\upsilon)$ and supported on end intervals of relative
width $O(\ell^{-10})$, a square in the range, or absence
of the range. The norms after multiplication are at most
$2V\exp(\ell^{-10})$. We use the refinements of
\eqref{eq:mean} on $(V,2V]$ and $(2V,4V]$, with diagonal
$o(V^2)$ on both intervals.

A nonprimitive product has the form $\rp\ra=(p)\rr$
with $\rr$ primitive. For each fixed $p,\rr$ there are
at most two choices. The character on $(p)$ is constant
in $j$ since $\omega((p))=1$. For the first range use
\eqref{eq:mean} on a bounded number of dyades at scale
$V/p^2$ to obtain norm $O(V/p^2)$ since $p^2=L^{o(1)}$.
In the other two ranges \eqref{eq:ordinary} and the ideal
second moment give
\[
         \ll L^{s\rate(\upsilon)/2+o(1)}
                  \left(\frac V{p^2}+\frac{\sqrt{XV}}p\right).
\]
These bounds sum to $o(V)$ since in the latter ranges
$p>e^{\ell^2}$, $\sum 1/p\ll\ell$ and $X/V\asymp L^{-\beta}$.

\subsect{Large prime sums on the first two ranges}
We state the remaining inputs of \cite{Roots} with their
ranges to clarify the dependence on the new weight.
By \cite[Lemma 10.3]{Roots} there is $\alpha_0>0$ depending
only on the field such that on any set of at most
$V^{\alpha_0}$ frequencies $|j|\le V$ the mean square in
\eqref{eq:ordinary} for norms in $(Z',2Z']$ is
$\ll Z'\sum|a_\ra|^2$ whenever $V^{9/10}\le Z'\le V$.
Also, by \cite[(11.2)]{Roots}, for an angular polynomial
$P_0$ with phase $\omega^j$ on prime ideals of split norm
in $(D_0,2D_0]$ and $R$ with that phase on primitive
ideals of norm at most $V_0'$, coefficients bounded by one,
\begin{equation}\label{eq:power}
 \sum_{|j|\le V}|P_0(j)^l R(j)|^2
       \ll (D_0^l V_0')^2\exp(C l\log(2l))(1+l\log(2D_0))^2
\end{equation}
if $l\ge1$ is integral and $D_0^l V_0'\ge V$.

Choose $0<4\xi<\alpha_0$ sufficiently small. On frequencies
with $|P_{D'}|\le(D')^{1-\xi}$ throughout the first range,
\eqref{eq:mean} bounds the norm of $R_{D'}$ by $O(V/D')$
since $D'=L^{o(1)}$. The saving $\exp(-\xi\ell^{3/10})$
pays for all intervals there.

If the test failed at $D_0$ but $|P_{D'}|\le(D')^{1-2\xi}$
throughout the second range, take
$l=\lceil\log D'/\log D_0\rceil$. Use
\[
  |P_{D'} R_{D'}|\le (D')^{1-2\xi}D_0^{-l(1-\xi)}
                             |P_{D_0}^l R_{D'}|.
\]
Apply \eqref{eq:power} with $V_0'=2V/D'$, dividing out the
coefficient bound in \eqref{eq:Dlaw}. Since
$D'\le D_0^l\le D'D_0$, the squared norm divided by $V^2$
is at most
\[
  \exp(-2\xi\log D'+2\xi\log D_0+O(l\log(2l)+\ell)).
\]
Here $l\log(2l)\ll\log D'\log\ell/\ell^{3/10}$
and $\log D'\ge\ell^2$, so both interval sums are harmless.

For failure on the second range apply \eqref{eq:power}
there with $R=1$, $l=\lceil\log V/\log D'\rceil$.
The number of remaining frequencies is
$\le V^{4\xi+o(1)}$ since $l\log(2l)=o(\log V)$.
Use the third range. The sparse estimate above gives
norm $\ll (V/D')L^{O(1)}$ for $R_{D'}$ on this set.
For the nonprincipal characters under consideration,
\cite[Lemma 10.4]{Roots} gives $P_{D'}\ll_N D'L^{-N}$
for every fixed $N$ since $\log D'\ge L/\ell^{12}$,
$m$ is fixed, $|h|\le C_2X$ and the interval ends before
$2D'$. This pays for all $O(L\ell^{10})$ intervals.
Removing the fixed truncation on $d_0$ proves \eqref{eq:angular}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:pair}]
We detail the passage from \eqref{eq:angular} to pairs
as in \cite[Section 12]{Roots}. Choose coordinates for
$Q=[a,b,c]$ with $a>0$, and put
\[
       z_v=a v_1+\tfrac12(b+\sqrt\Delta)v_2,\qquad
       \NN z_v=a Q(v).
\]
The lattice has fixed index in $\OO$. The content of $z_v$
divides this index by primitivity of $v$. After fixing
the content and dividing it out, the lattice and residue
requirements, including primitivity of $v$ at the index
primes, are fixed congruences. At other primes primitivity
of the new element suffices. The resulting fixed factor
in the norm contributes a fixed Liouville sign and does
not change $D_\upsilon$. Take a common period $P_m$ of units
preserving these conditions. They form a subgroup of
fixed index in the proper automorphisms, by
\cite[Section 3]{Roots}. Divide by the index after counting.
For real signature the two elements are on the same component
since $M>0$. Negate both when necessary.

The conjugates of $\bar z_v z_w$ are $a(M\pm k\sqrt\Delta)/2$.
Hence
\[
   M/Y=2\sqrt{de}/Y+O_Q(X^{-2}),\qquad
   \ang(z_w)-\ang(z_v)=
           \frac{\sqrt{|\Delta|}\, k}{2\sqrt{de}}+O_Q(X^{-3})
\]
with the small positive difference. Given the two vectors
separately modulo the units, a gap in the required small
interval modulo $P_m$ determines a unique relative return,
and thus a simultaneous orbit. We may therefore use a
fixed smooth function of $d/Y,e/Y$ and the gap times $X$,
zero near nonpositive gaps. Errors cost $o(KY)$ by the
positive bound $O(Y)$ per determinant from \eqref{eq:matrix}
and the two lists. Replace $d/Y,e/Y$ by a fixed fine
rectangular mesh at arbitrarily small relative cost by
the same bound.

For each resulting smooth gap test the Fourier coefficients
of its periodization are $O_N(X^{-1}(1+|h|/X)^{-N})$.
Up to $C_2 X$ use \eqref{eq:angular} on each residue
class and norm interval, with Cauchy's inequality.
This gives $o(Y^2/X)$. On any block of $O(X)$ consecutive
frequencies the squared norm is $O(Y^2)$ by \eqref{eq:mean},
enlarging to a block of length comparable to $X$,
splitting into the $g$ subperiods and absorbing the center
frequency into the coefficients. Indeed on each subperiod
the remaining phase is the ordinary one on $P_1$, up to a
fixed twist for each residue of $h$ modulo $g$.
Let $C_2$ tend to infinity and then the mesh tend to zero.
Since $Y^2/X=KY$, this proves \eqref{eq:pairs}.
\end{proof}

%% file: projection.tex
\section{Averaging a prescribed vector residue}\label{sec:projection}

We prove \eqref{eq:sone}. Proposition~\ref{prop:pair}
allows fixed congruences, whereas $b=1$ in \eqref{eq:orb}
prescribes a residue modulo the growing integer $k$.
We adapt \cite[Lemma 14.1]{Roots}, keeping separate prime
counts inside and outside $\cB$.

\subsect{How many exchanges are available}
Choose a sufficiently small fixed $\gamma\in(0,a_0)$ such that
\begin{equation}\label{eq:room}
       (1-\gamma-\theta s)\log4>1+\beta+\eta-s+s\rate(\theta) .
\end{equation}
This is possible by the strict upper bound in
\eqref{eq:beta}. Take the full intervals of logarithms
of step $L^{-2}$ in $[L^\gamma,T]$ that do not cross
either end of the band $\cB$. A movable position is a
split prime in these intervals occurring exactly once
in $de$. We use its logarithm rounded down to the
left endpoint. The partial end intervals can be left
out of the exchanges. Their probability of any occurrence
is $o(1)$ also under the weights, by the prime number
theorem and the independent normalized laws on the other
positions. At an endpoint one may keep or discard a single
prime with the same bound.

Here and in Section~\ref{sec:common}, view the two
lists on $d,e$ under the positive weight $D_\upsilon(d)D_\upsilon(e)$
in the model of Section~\ref{sec:bases}. We may suppose
that no prime in the movable range is repeated in $de$,
since the sum of the probabilities is
$O(\exp(-L^\gamma))$. The counts on each side inside and
outside $\cB$ are respectively
\[
           \upsilon s\ell+O(\ell^{2/3}),\qquad
                  (1-\gamma-s)\ell+O(\ell^{2/3})
\]
except on lists of mass $o(1)$, by \eqref{eq:Dlaw} and
the mean and variance of the count outside. In particular
there are at most $\ell^2$ positions. Keep the two counts
on each side fixed. If $J$ denotes the set of positions
assigned to $d$, the number of assignments is a product
of two binomial coefficients. Stirling's formula gives
\begin{equation}\label{eq:choices}
           N_0=L^{(1-\gamma-\theta s)\log4+o(1)} .
\end{equation}
Given the positions and counts, the observed assignment
$J_0$ is uniform among them. Write $U_J=\prod_{p\in J}p$
and let $h(J)$ be the integer part of $\ell$ times the
sum of the rounded logarithms in $J$. There are at most
$L^{1+o(1)}$ values of $h(J)$.

We record the distribution of residues used twice below.
Up to an error $O_N(L^{-N})$ in total variation for each
fixed $N$, we may use two independent lists of labeled
Poisson draws with intensities $2/p$ on the split primes
in the movable range, before weighting. This follows by
summing $O(p^{-2})$ per prime. The weights and the later
bounded tests cost only fixed powers of $L$, and we may
keep labels even in the negligible event of repeated
positions. Given counts and sides, positions in each
of the two ranges are drawn with weights $1/p$.
Given their rounded logarithms, the residues modulo any
$q\le L^{C_4}$ divisible by the conductor of $\chi$
are independent uniform elements of $\ker\chi$ on the
units modulo $q$, to the same accuracy. Indeed on a
complete interval and for any such residue $u$,
\begin{equation}\label{eq:sw}
 \sum_{\substack{t\le\log p<t+L^{-2}\\ p\equiv u\bmod q}}\frac1p
        =\frac1{\varphi(q)}
                  \int_t^{t+L^{-2}}\frac{\dd t'}{t'}
                         +O_N(L^{-N})
\end{equation}
by \SW\ and partial summation, since $t\ge L^\gamma$
and $q\le t^{C_4/\gamma}$. The main terms have a lower
bound by a fixed negative power of $L$. This calculation
conditions only on list data in the model. In particular it
makes no assertion about residues conditional on the entire
factorization of $de$.

\subsect{The fixed congruences}
Let $m_0$ be a fixed multiple of $2A$, the period of $l$
and the conductor of $\chi$. Write $k=k_0 k_1$ with $k_0$
supported on primes of $m_0$, $(k_1,m_0)=1$. By the bound
$O(X)$ per shift we may truncate $k_0$ at any large fixed
constant, at arbitrarily small relative cost since
$\sum_{p\mid j\Rightarrow p\mid m_0}1/j<\infty$.
Take $k\ge c_0K$ as in Section~\ref{sec:weighted}.
To fix $n\equiv u,r\equiv v_0\bmod m_0$ keep
$b\equiv1\bmod k_0$ and
\begin{align}
  M-2d-k(B+2Au)&\equiv0\bmod 2A m_0 k_0,\nonumber\\
  d+e-M-Ak^2v_0&\equiv0\bmod A m_0 k_0^2.            \label{eq:fix}
\end{align}
When $b\equiv1\bmod k_1$, \eqref{eq:orb} supplies the
divisibilities by $k_1,k_1^2$ respectively. Thus the
two tests are exact, and with $d,e$ modulo $m_0$ determine
the periodic factors. Let $q_0$ be a common fixed modulus
for these tests supported on the primes of $m_0$.

\subsect{Replacing the condition modulo $k_1$}
We claim that in the contribution of this shift to
$\cS(1)$ we may replace $\ind_{b\equiv1\bmod k_1}$ by
$1/\varphi(k_1)$ with error $o(Y/k_1)$, keeping all the
preceding fixed tests and extending \eqref{eq:coords}
as real formulae. Both positive sums with weight $D_\upsilon(d)D_\upsilon(e)$
are $O(Y/k_1)$ by \eqref{eq:matrix}. For the first impose
the given multiple, for the second count only unit multiples
before division by $\varphi(k_1)$. In both cases the multiple
is independent of the lists in the box model. Thus the
exceptions in the preceding calculation cost $o(Y/k_1)$
on each positive sum separately.

Keep $k,M$, the nonmovable parts of $d,e$, the union of
movable positions, the counts, $h(J_0)$ and
$bU_{J_0}\bmod k$ fixed. By \eqref{eq:move} all assignments
in the cell $h(J)=h(J_0)$ are admissible before the
congruence tests, with $s_1=U_J/U_{J_0}$ and the new
residue $b/s_1$. Complete each group with zero terms off
the support. Since $|\log s_1|\le\ell^{-1}+2\ell^2 L^{-2}$,
all groups meeting the support stay in a slightly larger
compact set in the four normalized variables. Replacing
the smooth test by one value there per group costs
$o(Y/k_1)$ by the two positive estimates. The signed
product $W_1(d)\overline{W_1(e)}$ is constant. The remaining
fixed tests are determined within the group by $U_J\bmod q_0$.

Under uniform assignment at the given counts write
$\pi_{h',a_0',a_1'}$ for the mass in cell $h'$ with product
residues $a_0',a_1'$ modulo $q_0,k_1$. Let $\pi_{h',a_0'}$
and $\pi_{h'}$ be its marginals, and put
\[
    E_{h',a_0',a_1'}=\abs{\pi_{h',a_0',a_1'}
                     -\pi_{h',a_0'}/\varphi(k_1)}.
\]
Given the rounded logarithms, \eqref{eq:sw} applies on
$\ker\chi\bmod q_0$ times the units modulo $k_1$.
Two distinct assignments have uniform quotient of products
there, since at least one independent position occurs
to exponent $1$ or $-1$. Hence the expected squared
distance from the uniform residue vector of mass $\pi_{h'}$,
summed over the cells, is at most $1/N_0+O_N(L^{-N})$.
Indeed only equal assignments survive in the expansion.
Projecting away the mean in $a_1'$ alone only decreases
this bound for $\EE\sum E_{h',a_0',a_1'}^2$.
There are $L^{1+\beta+o(1)}$ entries at most, so by
\eqref{eq:room} and Cauchy's inequality
$\EE\sum E_{h',a_0',a_1'}=o(1)$.

For clarity, the selected residue is prescribed, while the
last estimate sums over all residues. In a group put
$b_*=bU_{J_0}\bmod k_1$. The original test selects
$a_1'=b_*$. The absolute error per assignment in this
group, apart from $O(D_\upsilon(d)D_\upsilon(e))$, is bounded by
\[
            \frac{1}{\pi_{h(J_0)}}\sum_{a_0'}
                                  E_{h(J_0),a_0',b_*}.
\]
Charge this quantity to every member of the group.
It is at most two and is a function only of the lists
and the multiple $b\bmod k_1$. In the box upper bound
discard all other congruences, retaining the unit condition
on this multiple. It is uniform over all $k_1$ residues
before that condition. Summation gives $1/k_1$ times
the sum over $b_*$, since multiplication by $U_{J_0}$
permutes the units. Averaging over the observed cell next
cancels the denominator. This proves the claimed error.

\subsect{Conclusion for $\cS(1)$}
Use
\[
       \frac1{\varphi(k_1)}=\frac1{k_1}
                 \sum_{j\mid k_1}\frac{\mu^2(j)}{\varphi(j)} .
\]
For fixed $k_0,c_0$ the terms with $j>R$ cost
$O_{k_0,c_0}(Y\sum_{j>R}1/(j\varphi(j)))$ by the
$O(Y)$ count per determinant. This series converges by
Euler products. Each remaining term has factor $1/K$
and the smooth factor $k_0/(k/K)$. The restrictions
$k_0\mid k$, $(k/k_0,m_0)=1$, $j\mid k/k_0$,
$w\equiv v\bmod k_0$, \eqref{eq:fix} and the periodic
weights give invariant tests on the vectors modulo
fixed integers. Drop the $O(1/X)$ translation in
\eqref{eq:coords} at negligible cost by the positive bound.
Apply Proposition~\ref{prop:pair} and divide by $K$
to obtain $o(Y)$ for each term. Release the fixed
truncations in reverse order. This proves \eqref{eq:sone}.

%% file: common.tex
\section{Sieving the common modulus}\label{sec:common}

In the second moment we can enlarge the support of $V_0$
at small fixed primes. Take $B_*>5$ larger than every
prime dividing $2A\Delta q_*$, with $q_*$ as in
\eqref{eq:common} and divisible by the conductor of $\chi$.
Let $\cP$ be the split primes $B_*<p\le e^H$ outside $\cB$.
Put
\begin{equation}\label{eq:major}
 V(r)=H L^{-s}D_\theta(r)\prod_{p\in\cP}\ind_{p\nmid r},\qquad
 c=H L^{-s}(\EE D_\theta)\prod_{p\in\cP}\left(1-\frac2{p+1}\right).
\end{equation}
Here $\EE D_\theta$ is the single-column mean of \eqref{eq:Dlaw},
so $c\asymp_P\log B_*$ by Mertens' theorem, for each
$B_*$ fixed and $X$ sufficiently large. Since $V\ge V_0$
and $\cS(c)=o_{B_*}(XK)$ by \eqref{eq:sone}, it suffices to show
\begin{equation}\label{eq:target}
    \limsup_{X\to\infty}\frac{|\cS(V)-\cS(c)|}{XK}
                     \ll_{P,F,l}\frac{\log B_*}{\sqrt{B_*}} .
\end{equation}
The first factor of Cauchy's inequality still uses
\eqref{eq:vr} with $V_0$.

\subsect{Cells preserving the progression}
The positive first moments with $V+c$ in place of $V_0$
in Section~\ref{sec:weighted} cost an additional factor
$O_P(c)$. We can again discard the diagonal and cut off
$k<c_0K$, now at cost $O(c c_0 XK)+o_{B_*}(XK)$.
For a fixed $c_0K\le k\ll K$ we prove the bound
\begin{equation}\label{eq:shift}
          O_{P,F,l}(Xc/\sqrt{B_*})+o_{B_*,c_0}(X)
\end{equation}
for the difference on this shift. The constant in the
first term will be independent of $c_0$.

Start on the progressions themselves, at $b=1$.
Use the positions, counts and rounded sums of
Section~\ref{sec:projection}. Include in the cell $C$
both $h(J_0)$ and $U_{J_0}\bmod kq_*$. Keep the other
data fixed as before. For $J\in C$ let
\[
             s_J=U_J/U_{J_0},\qquad w_J=(s_J-1)/k .
\]
By \eqref{eq:common}, all assignments in $C$ are legal,
with the same periodic data and
\begin{equation}\label{eq:rj}
                         Ar_J=s_J^{-1}Q(z-w_Jv).
\end{equation}
Their signed product $W_1(d)\overline{W_1(e)}$ is constant.
Complete groups and freeze the smooth test as before.
By \eqref{eq:coords} the variation of $n/X,r/Y_0$ is
$O_{c_0}(\ell^{-1}+\ell^2 L^{-2})$. For each $c_0$
and all sufficiently large $X$, the enlarged boxes
can thus be taken in fixed compact sets independent of
$c_0$. The cost of the smooth replacement is
$o_{B_*,c_0}(X)$ by the first moment with $V+c$.
Lists outside the count restrictions used in \eqref{eq:choices}
can be paid for on the original positive sum by independence
to the precision of Section~\ref{sec:weighted}. This applies
also to the partial end intervals, since on the full band
the three lists have product law to that precision.
The restrictions are invariant in the groups.

It remains to charge to each member the absolute value of
\[
               A_C=\frac1{|C|}\sum_{J\in C}(V(r_J)-c)
\]
times $D_\upsilon(d)D_\upsilon(e)$, apart from a bounded factor. We bound
the sum of $|A_C|^2$ over members with weight
$D_\upsilon(d)D_\upsilon(e)$. By positivity we extend this sum
to all incidences in the enlarged compact boxes with the
retained lists. Thus no test of whether a group meets the
original support is required in the model. The total mass
of this weight on the enlarged boxes is $O_P(X)$, uniformly in $c_0$.
We need the list comparison for only two uniformly chosen
assignments $J,J'$ in $C$, independently with replacement
given the first observation. In particular we do not
apply that comparison to a test for an unbounded number of
directions at one prime.

\subsect{Prime observations in the second moment}
At the first stage observe the movable occurrences and
their sides. For definiteness activate at any $p\mid de$
in the movable range, record the lift modulo $p^2$, and
discard nonsimple occurrences. In $V$ ignore all primes
of this active list, both in the sieve condition and in
the count $j(r)$. This can be done before taking the
second moment on the cells. Indeed the error of this change
on the original terms is negligible, also in the enlarged
boxes. For it to matter requires $p\mid r$ and $p\mid de$,
with probability $O(p^{-2})$ by the two distinct directions.
All weights are polynomial in $L$ and the sum starts above
$\exp(L^\gamma)$. The list removed is the same throughout
a cell. Denote the modified weight by $V^\circ$.

Condition now on the first observation in the model.
At each inactive prime tested in \eqref{eq:major} or $D_\theta$,
$s_J$ is a unit. If $p\mid k$, $w_J$ is still defined
modulo $p$, since $k\mid U_J-U_{J_0}$ and $p\nmid U_{J_0}$.
Within the movable range the direction $z-w_Jv$ is
distinct from $v$ and $v+kz$, by determinants $1$ and
$1+kw_J=s_J$ up to sign. Thus its probability of being
a zero of $Q$ given inactivity is $2/(p+1)+O(p^{-2})$.
Indeed a zero together with activation has probability
$O(p^{-2})$. For two distinct directions the conditional
joint probability is still $O(p^{-2})$. These errors,
and the cost of omitting at most $\ell^2$ active places
in the corresponding product laws, are $O_N(L^{-N})$ in
total for every fixed $N$. Outside the movable range the
unconditional local laws apply.

For two assignments their directions coincide precisely when
\begin{equation}\label{eq:collision}
                             kp\mid U_J-U_{J'} .
\end{equation}
For $J\ne J'$ the difference is nonzero and of absolute
value at most $\exp(O(L))$ by the list length and $T$.
At primes in $\cB$ satisfying \eqref{eq:collision}
the sum of $1/p$ is then $O(L\exp(-L^{a_0}))$. At the
other primes of $\cB$ the difference from two independent
occurrences costs $O(p^{-2})$. It follows that we may
use independent copies of the original count laws for
$D_\theta(r_J),D_\theta(r_{J'})$, at negligible cost even with the
pointwise bounds on $V$. For a single assignment,
$\EE V^\circ(r_J)=c+O_N(L^{-N})$. For two distinct
assignments, at primes in $\cP$ with distinct directions
the probability of avoiding both zeros in the unconditioned
law is
\[
         1-\frac4{p+1}+\frac2{p(p+1)}
                           \le\left(1-\frac2{p+1}\right)^2 .
\]
A coincidence costs a relative factor $1+2/(p-1)$.
Consequently, for distinct assignments the conditional
expectation of $(V^\circ(r_J)-c)(V^\circ(r_{J'})-c)$
is bounded above by
\begin{equation}\label{eq:cov}
 c^2\left\{\prod_{\substack{p\in\cP\\kp\mid U_J-U_{J'}}}
                     (1+2/(p-1))-1\right\}+O_N(L^{-N}).
\end{equation}
We may include active primes in this upper bound. Only
an upper bound for the covariance is needed.

\subsect{Averaging the coincidences}
We claim that the expected value of the braces in
\eqref{eq:cov}, with the indicator $J\ne J'$, is
$O(1/B_*)+o_{B_*}(1)$, including the bounded mass of
the first-stage weights. For this step use the labeled
positions of Section~\ref{sec:projection}. Condition on the
counts, rounded logarithms, observed assignment and the
residues of all positions modulo $kq_*$. This determines
the cell and the law of $J,J'$. For each squarefree
$b'\le L^4$ supported on $\cP$, the residues modulo
$kq_* b'$ are uniform among the unit lifts to arbitrary
logarithmic precision, by \eqref{eq:sw}. Neither the
weights nor the cell read these lifts. For $J\ne J'$ a
position in the symmetric difference occurs to exponent
one or minus one in the quotient. It follows that
\begin{equation}\label{eq:lift}
 \Prob(kb'\mid U_J-U_{J'}\mid\text{conditioned data},J,J')
 \le\frac{\varphi(kq_*)}{\varphi(kq_* b')}+O_N(L^{-N})
 \le\frac1{\varphi(b')}+O_N(L^{-N}).
\end{equation}
In fact the quotient already equals one modulo $kq_*$
and $(b',q_*)=1$. At $p\mid k$ one more power of $p$
is required. This is the reason for retaining $k$
in \eqref{eq:collision}.

For $p>L^4$ the sum of the coincident $1/p$ is
$O(L^{-3})$ by the size of the nonzero difference.
In the labeled model we can ignore repetitions at
negligible cost even with the full product bounded by a
power of $L$. The product on $p\le L^4$ is $O(\ell^2)$
by Mertens' theorem. On $\ell^{10}<p\le L^4$ the cost
of removing the factors in expectation is at most
\[
      \ll \ell^2\sum_{\ell^{10}<p\le L^4}
              \frac1p\left(\frac1{p-1}+O_N(L^{-N})\right)=o(1)
\]
by \eqref{eq:lift}. Expand the product on $p\le\ell^{10}$.
For $\sigma=1/(10\log\ell)$ the tail $b'>L^4$ is at most
\[
       L^{-4\sigma}\prod_{p\le\ell^{10}}
                              (1+2p^\sigma/(p-1))=o(1).
\]
For the remaining $b'>1$ use \eqref{eq:lift}. This gives
$\prod_{p>B_*}(1+2/(p-1)^2)-1+o(1)\ll1/B_*+o(1)$,
as claimed.

\subsect{Equal assignments}
For $J=J'$ the conditional second moment about $c$ is
$\ll c L^{\eta-s+s\rate(\theta)+o(1)}$ by the single mean and
the maximum in \eqref{eq:Dlaw}. Given the positions and
counts, the observed assignment is uniform, and averaging
$1/|C|$ over it gives the number of nonempty cells divided
by $N_0$. There are at most $L^{1+\beta+o(1)}$ cells.
The diagonal contribution therefore tends to zero by
\eqref{eq:room} and \eqref{eq:choices}.

The comparison of Section~\ref{sec:bases} applies to this
second moment by first recording the movable lists and
then testing the two chosen directions on the inactive
primes, using the same matrices. We have proved an upper
bound $O_P(X c^2/B_*)+o_{B_*,c_0}(X)$ on the weighted
sum of squares of the modified cell averages.
Cauchy's inequality gives \eqref{eq:shift}. Sum on $k$
and let $c_0$ tend to zero to obtain \eqref{eq:target}.
Finally let $B_*$ tend to infinity. This proves
$\cS(V_0)=o(XK)$ and hence Proposition~\ref{prop:progressions}.
Together with Sections~\ref{sec:three}--\ref{sec:spread}
it proves Proposition~\ref{prop:overlap}.

%% file: telescoping.tex
\section{Summing the small prime factors in stages}\label{sec:telescope}

We turn to Proposition~\ref{prop:product}. Write
\[
  N_-=XL^{-B_1},\quad N_+=X e^W,\quad
      \cP_0=\{p:e^{3W}<p\le X^{1/1000}\},
\]
where $B_1$ is a sufficiently large fixed constant.
We treat here the $k=ac$ in $[N_-,N_+]$ avoiding $\cP_0$.
Taking absolute values throughout would cost a factor $W$
more than we can afford. Instead, we sum over all ways
of distributing small prime powers among $a,b,c$.
The signs then give an exact identity away from the
moving boundaries.

\subsect{Two positive counts}
Write $k\sim N$ for $N<k\le2N$. For
$N_-/2\le N\le X^{1.03}$, use a positive majorant
$A_N(k)$ for either of
\[
   \ind_{k\sim N}\sum_{n\in I}\ind_{k\mid P(n)},\qquad
   \ind_{k\sim N}\sum_{n\in I}\rho(k)/k .
\]
It may be chosen so that, with the sum over multiples of $d$,
\begin{equation}\label{eq:g}
       \sum_{d\mid k} A_N(k)=X c_* g(d)+r_d,\qquad
       \sum_{d\le X^{1/5}}\tau(d)^h|r_d|\ll_{P,h}X^{0.91}
\end{equation}
for each fixed $h\ge0$, with $c_*\asymp_P1$.
Indeed use fixed nonnegative smooth majorants in $k/N,n/X$.
For $N<X$ the first count is $\ll X\rho(k)/k$ on the block,
so a constant multiple of the reference majorant suffices.
For $N\ge X$ the cost of passing from the smoothed incidence
to the continuous reference is, by \cite[Theorem 19.1]{Sectors},
\[
          \ll L^{O_h(1)}(X^{3/4+1/10}+\sqrt N+X\sqrt{X^{1/5}/N})
\]
in the indicated norm. For the reference use partial
summation with \cite[(20.1)]{Sectors},
\[
      \sum_{j\le t}\rho(dj)
        =c(d)t+O_P(\tau(d)^{O(1)}\sqrt t\log(2t)).
\]
One can take the smooth integral in $n$ directly in this
majorant. The summed error is
$\ll X L^{O_h(1)}\sqrt{X^{1/5}/N}$. Here
$g(d)=c(d)/(d c(1))$ is multiplicative, with
$g(p^i)\ll_P p^{-i}$. At a good prime it is zero on
positive powers if inert and
$g(p^i)=2/(p^{i-1}(p+1))$ for $i\ge1$ if split.
These follow by dividing the local series on multiples
by the unrestricted series, at a split prime
$1+2/(p-1)$.

We give a harmonic interval bound used also in
Section~\ref{sec:reference}. Put $r_\chi=\mathbf1*\chi$
and $r_z(h)=r_\chi(h)\ind_{P^-(h)>e^z}$ for $z\ge1/2$.
Then for $w\ge0$
\begin{equation}\label{eq:harm}
   \sum_{\log h\le w}\frac{r_z(h)}h\ll_P 1+w/z,\qquad
   \sup_{u\in\R}
   \sum_{\substack{u\le\log h\le u+1\\h>1}}\frac{r_z(h)}h
                                       \ll_P 1/z .
\end{equation}
The first estimate follows from the Euler product and
Mertens' theorem. For the second, insert
\[
 r_z(h)\log h=
  \sum_{\substack{p^i m=h\\p>e^z,\ i\ge1}}
                  (1+\chi(p)^i)(\log p)r_z(m).
\]
For fixed $m$ the sum of $(\log p)/p^i$ on the translated
unit interval is bounded, by Chebyshev's estimate and the
sum on powers $i\ge2$. Use the first bound and divide by
$\max(z,u)$ on the left. The sum is empty if $u+1<z$.

For an integer $k$ write $t(k)$ for its full part supported
on $p\le e^{3W}$, and $s_z(k)$ for that supported on
$p\le e^{2z}$. For $1/2\le z\le W$ put $\xi=1/(8z)$ and
consider the restrictions
\begin{equation}\label{eq:avoid}
   p\nmid k\quad(p\le e^z\ \text{or}\ p\in\cP_0),\qquad
                       t(k)\le X^{1/50}.
\end{equation}
For any interval $\cJ$ of length $O_P(1+z)$ we claim
uniformly on the above blocks that
\begin{align}
  \sum_{k\ \text{as in }\eqref{eq:avoid}} A_N(k)\tau(k)s_z(k)^\xi
                   &\ll_P \frac X L (W/z)^2,                  \label{eq:weightone}\\
  \sum_{k\ \text{as in }\eqref{eq:avoid}} A_N(k)s_z(k)^\xi
       \sum_{\substack{c\mid k,\ c\le e^{5W/2}\\\log c\in\cJ}}1
                   &\ll_P \frac X L (W/z).                    \label{eq:weighttwo}
\end{align}

\subsect{The absence condition}
Use only good split primes from the two forbidden ranges.
For their squarefree products put $h(p)=g(p)/(1-g(p))$,
extended multiplicatively. Let $\cR$ be those products up
to $X^{1/20}$, including one. Then
$G=\sum_{d\in\cR}h(d)\gg_P zL/W$. Indeed this is the
order of the complete product by Mertens' theorem. Under
the probability proportional to $h$ on all products the
mean log is $\sum g(p)\log p\le2\log(X^{1/1000})+O_P(1)$,
so at least half the mass remains.

For completeness use the Selberg weights determined by
\[
       \sum_{\substack{e\in\cR\\r\mid e}}g(e)\xi_e
                          =\mu(r)h(r)/G\qquad(r\in\cR).
\]
Inversion gives $\xi_1=1$ and $|\xi_e|\le h(e)/g(e)\le\tau(e)$.
Since $1/g((e,f'))=\sum_{r\mid(e,f')}1/h(r)$,
\[
           \sum_{e,f'\in\cR}\xi_e\xi_{f'}g([e,f'])=1/G ,
\]
where $[e,f']$ denotes the least common multiple.
Majorize the absence by $(\sum_{e\in\cR,e\mid k}\xi_e)^2$.
Thus prescribing a divisor $d$ prime to the sieve primes
costs $X c_*g(d)/G$ in the main term of \eqref{eq:g}.

For \eqref{eq:weightone} note that $\tau(k)\ll\tau(t(k))$
since there are boundedly many larger prime factors.
Expand $\tau(t(k))s_z(k)^\xi$ in divisors $d\mid t(k)$.
The coefficients are multiplicative and nonnegative,
equal on $p^i$, $i\ge1$, to one for $2z<t_p\le3W$
and to
\[
                 (i+1)p^{i\xi}-i p^{(i-1)\xi}
\]
for $z<t_p\le2z$. Their sum against $g(d)$ is $\ll_P W/z$.
Indeed the range $(2z,3W]$ in logarithms costs $O_P(W/z)$
by Mertens, and the shorter range costs $O_P(1)$ since
$p^\xi\le e^{1/4}$, $\xi\le1/4$ there. This yields
the first estimate in the main term.

For \eqref{eq:weighttwo} fix $c$ as indicated and write
$k=cj$. Expand $s_z(j)^\xi$ on divisors $d\mid j$ with
local coefficients $p^{i\xi}-p^{(i-1)\xi}$ for
$z<t_p\le2z$. These have bounded total density.
At good primes $g(p^{i+j})\le g(p^i)g(p^j)$ for positive
$i,j$. At the finitely many other primes replace the
factors at $p^i$ by $C_P p^{-i}$ for $i\ge1$ with $C_P$
large. The modified majorant $g^+$ gives
$g(cd)\le g^+(c)g^+(d)$, and
\[
           \sum_{\substack{\log c\in\cJ\\P^-(c)>e^z}}
                                   g^+(c)s_z(c)^\xi\ll_P1 .
\]
To see this split off all primes with $t_p\le2z$, and
all exceptional primes. These have bounded mass by the
same products. On the remainder $g^+(c)\le r_z(c)/c$,
so use \eqref{eq:harm} on the translated interval, counting
one separately. This proves the second main term.

In both applications $d\le X^{1/50}$, and any extra $c$
is $\le e^{5W/2}$. All moduli $d[e,f']$ or $cd[e,f']$
are below $X^{1/5}$. Their coefficients in absolute value
are bounded by a fixed power of the divisor count times
$X^{1/100}$, since $\xi\le1/4$. Thus \eqref{eq:g} absorbs
the errors in both estimates.

\subsect{Telescoping}
Write $m=P(n)$, let $m_z$ be its part supported on
$p\le e^z$, and put
\[
  \Phi_n(a,c)=\ind_{a,c\le R_n}\ind_{N_-\le ac\le N_+}.
\]
Define
\[
  T_z=\sum_{n\in I} f(m_z)
          \sum_{\substack{ac\mid m,\ P^-(ac)>e^z\\
                         p\nmid ac\ (p\in\cP_0)}}
                         f(a)\mu(c)\Phi_n(a,c).
\]
For the reference $T'_z$ replace the divisibility by the
weight $\rho(ac)/(ac)$ and $f(m_z)$ by
\[
        C_z=\prod_{p\le e^z}\sum_{i,j\ge0}
                 \frac{f(p^i)\mu(p^j)\rho(p^{i+j})}{p^{i+j}} .
\]
Then $|C_z|\ll_P1$, since each good factor is
$1-2\rho(p)/p+O(p^{-2})$. At $z=1/2$ the difference
$T_z-T'_z$ is exactly the required part of \eqref{eq:prod}.
Double $z$ until $W/2<z\le W$. To get from $T_z$ to
$T_{2z}$, remove all primes of logarithm at most $2z$
from $a,c$ to give $a',c'$, and use $\Phi_n(a',c')$
in place of $\Phi_n(a,c)$. This is exact, since at each
new $p^v\parallel m$ the assignments sum to
\begin{equation}\label{eq:powerid}
               \sum_{i+j\le v} f(p^i)\mu(p^j)=f(p^v).
\end{equation}
It works also for $\mu$ with $v\ge2$.
For $T'_z$ the same replacement inserts precisely the new
local factors of $C_{2z}$, without division by $C_z$.
Each sum on prime powers converges absolutely.

Before bounding a difference we may discard
$t(k)>X^{1/50}$ for $k=ac$, with error $O_N(X L^{-N})$.
For the incidence count, such an $m$ has a divisor $d$
supported on $p\le e^{3W}$ in
$(X^{1/50},X^{1/50}e^{3W}]$, by successive multiplication.
Count in progressions and use Rankin's bound with exponent
$1/(3W)$. The harmonic sum of $\rho(d)/d$ on this set is
$\ll_P \exp(-L/(150W))L^{O(1)}$ by the Euler product.
Insert multiplicities by \eqref{eq:mom} and Cauchy's
inequality. For the reference, even if only
$\Phi_n(a',c')$ holds, the part of $k$ above $e^{3W}$
is at most $N_+$. Sum its divisor weights harmonically
and use the same Rankin estimate on $t(k)$ with any fixed
power of $\tau$ inserted. Thus all remaining dyades have
$N_-/2\le N\le X^{1.03}$, since $k/(a'c')\le X^{1/50}$.

At the last stage \eqref{eq:weightone} on $O(W)$ blocks
gives $O_P(XW/L)$ for each sum. In a difference first
change the two upper bounds on $a,c$ at $k\in[N_-,N_+]$,
then the interval on $k$ with the upper bounds already
changed. Group by $jz\le\log s_z(k)<(j+1)z$, $j\ge0$.
Both estimates \eqref{eq:weightone} and \eqref{eq:weighttwo}
then give a gain $e^{-j/8}$ on removing $s_z(k)^\xi$.

For a change of the interval on $k$, $\log k$ lies within
$(j+1)z$ of an endpoint. By \eqref{eq:weightone} on
$O((j+1)z)$ blocks the cost is
\[
                 \ll_P e^{-j/8}(j+1) X W^2/(zL).
\]
For $a>R_n\ge a'$ one has
$c\le N_+/R_n\le e^{5W/2}$ for large $X$ since $U\le W$.
In each block for $k$, $\log c=\log k-\log a$ lies in an
interval of length $O_P(1+(j+1)z)$ common to all $n\in I$.
Use $O_P(j+1)$ intervals in \eqref{eq:weighttwo}. Summing
over $O(W)$ blocks gives the same cost as above. The other
upper bound is symmetric. Summing over $j$ and then over
the doubling sequence of $z$ proves
\begin{equation}\label{eq:nomark}
                       |T_{1/2}|+|T'_{1/2}|\ll_P X W^2/L .
\end{equation}
The positive sieve is used only for the last stage and
for the changes at the boundaries.

%% file: threshold.tex
\section{Products with a prime in the middle range}\label{sec:threshold}

We finish Proposition~\ref{prop:product}. We first describe
three tools for handling sharp restrictions.

\subsect{The bilinear estimate}
For $1\le M,D\le X$, $MD\ge X$ and $MD^4\le X^2$,
\cite[Theorem 2.1]{Sectors} gives
\begin{equation}\label{eq:type}
 \left|\sum_{m\sim M,\ d\sim D}\alpha_m\beta_d
                  \sum_{n\in I}\mathcal E_n(md)\right|
    \ll L^{O_h(1)}\left(\sqrt{MX}
                       + X(MD^4/X^2)^{1/8}\right)
\end{equation}
if $|\alpha_m|\le\tau(m)^h$, $|\beta_d|\le\tau(d)^h$
for fixed $h\ge0$. There is no coprimality condition.
The theorem allows $I$ in any fixed constant multiple of
$[-X,X]$, with dependence on that constant. Thus a change
of scale by a fixed factor is allowed when all the size
conditions hold at the new scale.

\subsect{Comparisons}
An inequality between a real function of one index and
a real function of another, on sets of size $X^{O(1)}$,
can be separated exactly at cost $O(L)$ in the sum of
absolute coefficients. Give their values ranks in the
joint list, equal ranks for equal values. Expand the test
of the difference of the ranks on a cyclic group of order
four times the number of ranks plus one. For an interval
indicator the geometric sum bounds the coefficient at the
least absolute representative $j$ by $O(1/(1+|j|))$.
This also handles equality. We can make a bounded number
of such comparisons, then sum over factorizations on each
side before using \eqref{eq:type}. We use this argument
also with auxiliary labels attached to the indices.

\subsect{The two varying upper bounds}
On each of $O(L^E)$ subintervals of $I$ of length at most
$XL^{-E}$ freeze $R_n$ at the midpoint. For each fixed
$N_1$ this costs $O(XL^{-N_1})$ in total when $E$ is large
enough, even with any prescribed fixed power of the divisor
count as multiplicity. Indeed a change entails
$|d-R_n|\ll_P X e^{-U} L^{-E}$ for $d=a$ or $c$.
At fixed $d$ the possible $n$ lie in an interval of
length $O_P(XL^{-E})$ since $R_n'\asymp_P e^{-U}$.
The number of incidences of this divisor is
\[
  \ll_P\sum_{d\asymp_P Xe^{-U}}\rho(d)(1+XL^{-E}/d)
                \ll_P X(e^{-U}+L^{-E})
\]
by \cite[(20.1)]{Sectors}. Use Cauchy's inequality and
\eqref{eq:mom} for multiplicity. In the reference sum
use the bound for the length at fixed $a,c$ and the
harmonic moments in \eqref{eq:mom}. This counts the whole
boundary once, before summation on the subintervals.

\begin{proof}[Proof of Proposition~\ref{prop:product}]
For $ac<N_-$ and fixed $a,c$ the original inequalities
in $n$ give an interval. The error on the progressions
is at most $\rho(ac)$, so the sum costs $o(X)$ by
\eqref{eq:mom} with $B_1$ sufficiently large. On
$N_-\le k=ac\le N_+$ use \eqref{eq:nomark} for the
products avoiding $\cP_0$.

For the other products discard the cases $p^2\mid k$
with $p\in\cP_0$, at cost $O_{N_1}(XL^{-N_1})$ for each
fixed $N_1$. For incidences count $p^2\mid P(n)$ in
progressions. For the reference use the harmonic sum
on multiples of $p^2$. Both estimates allow divisor weights
by \eqref{eq:mom} since $p>e^{3W}$. Average over $p\mid k$,
$p\in\cP_0$, writing $k=pm$ and
$\nu(m)=\#\{q\in\cP_0:q\mid m\}$. The averaging factor
is $1/(1+\nu(m))$. For each $a_0c_0=m$ the two possibilities
\[
                     (pa_0,c_0),\qquad (a_0,pc_0)
\]
both have sign $-f(a_0)\mu(c_0)$. We can now allow the
discarded squares in this expression by the same upper
bound, so the separated sums will have no restriction
$(p,m)=1$. Freeze the two upper bounds and separate all
inequalities by ranks, including the dyadic block of $k$.
The resulting weights on $m,p$ are divisor bounded.

For $k\ge X$ take dyades $m\sim M,p\sim D$ meeting the
support. Then $M\le Xe^{-2W}$, $MD\ge X/4$ and
$MD^4/X^2\le X^{-1+3/1000}e^W$. Apply \eqref{eq:type}
at scale $X/8$, where $M,D\le X/8$ for large $X$.
This costs $O(X e^{-W} L^{O(1)})$ including the partitions
and comparisons.

For $N_-\le k<X$ a dyad $k\sim N$ can have $MD<X/8$.
We give details of the periodic version used here.
Keep the interval of $n$ after freezing, say $I_1$.
Smooth $k/N\in(1,2]$ and $n\in I_1$ with normalized
transition width $\delta_1=L^{-E_1}$ in $k/N,n/X$,
the first supported on $[1,2]$. Call the product $V(k,n)$.
Other cuts on $k$ may stay among the rank comparisons.
For $k=Nu$ the function
\[
     G(u,t)=\sum_{j\in\Z}V(k,k(t+j))-
                             \frac1k\int_\R V(k,v)\dd v
\]
is periodic of mean zero in $t$, with $C^8$ norm bounded
by a fixed power of $L$, since $X/N\ll L^{B_1}$.
Its sum over the roots $t=r/k$ is the smoothed discrepancy
with continuous reference.
By \cite[Lemma 12.1, (12.2)]{Sectors} with trivial label
and logarithmic parameter, the bilinear sum with this
sequence is $O_{N_1}(N L^{-N_1})$ for any fixed $N_1$,
provided $L^{B_2}\le p\le N^{1/3}L^{-B_2}$ with $B_2$
sufficiently large. The whole of $\cP_0$ lies in this
range for large $X$.

To check the transitions, the two strips in $k$ contain
$O(\delta_1 N+1)$ integers, with at most
$O((1+X/N)\rho(k))$ incidences each. In the strips in
$n$ sum over $O(\delta_1 X+1)$ integers and use
\eqref{eq:mom} and Cauchy's inequality for the divisors
of $P(n)$. For the reference use the harmonic moments
and the same widths, allowing $O(1)$ for replacing the
integer count by length. The resulting total with
divisor weights is $\ll X L^{O(1)}(\delta_1^{1/2}+X^{-1/3})$
with exponent independent of $E_1$. Thus choose $E_1$
to absorb all previous losses, then $N_1$ and $B_2$
for the periodic estimate. This proves \eqref{eq:prod}.
\end{proof}

%% file: curve.tex
\section{The lower edges for the two signed factors}\label{sec:curve}

\begin{proof}[Completion of the proof of Theorem~\ref{th:three}]
Section~\ref{sec:two} gives \eqref{eq:main} from
Propositions~\ref{prop:overlap} and \ref{prop:product}.
Work first with $\mathcal E_n(ac)$ as there.
Separate the two orders of $a,c$, assigning equality
to just one, and put $r=\max(a,c)$, $t=\min(a,c)$.
On the part to be deleted,
\[
           r\le R_n,\qquad rt>Xe^W,\qquad rt^4\le X^2 L^{-B_0}.
\]
Freeze the upper bound as in Section~\ref{sec:threshold}.
On any dyades $r\sim M,t\sim D$ meeting this region,
\[
          M,D\ll_P Xe^{-U},\qquad MD>Xe^W/4,\qquad
                        MD^4/X^2\le L^{-B_0}.
\]
Separate the order and product inequalities by ranks.
By \eqref{eq:type} the total, apart from the freezing
error, is
\[
              \ll_P X L^{C_5}(e^{-U/2}+L^{-B_0/8})
\]
for a fixed $C_5$ independent of $B_0$. This is $o(X)$
for $B_0$ large enough. If we delete only the part with
$t\le X^{1/4} e^{(1/4-\epsilon)U}$, use
$rt^4/X^2\ll_P e^{-4\epsilon U}$ instead.
Section~\ref{sec:two} permits us to remove the centering
in each case.
\end{proof}

In particular \eqref{eq:curve} itself implies the stated
lower bound on $t$ for large $X$, since
$t^4>X^2 L^{-B_0}/R_n\gg_P X e^U L^{-B_0}$.
For $a=X^{0.26+o(1)},c=X^{0.82+o(1)}$ the product exceeds
$Xe^W$ but $ac\,a^3=X^{1.86+o(1)}$, so these sizes
are removed. For $a=X^{0.52+o(1)},c=X^{0.58+o(1)}$
neither choice of the smaller factor in \eqref{eq:type}
would give the required saving. The next step uses a
different divisor of the same product.

%% file: choice.tex
\section{Choosing a divisor once}\label{sec:choice}

Assume the conditions of Theorem~\ref{th:div}. We prove
first that the family in \eqref{eq:delete} contributes
$O_{P,\delta}(X/L)$ with $\mathcal E_n(ac)$ in place
of divisibility. Work separately on the two intervals for
$k$ in \eqref{eq:delete}, so $J$ is fixed on each.
For a factorization $k=md$ put
\[
  Y_1=X e^{-J},\qquad F_1=X^2e^{-3J},\qquad
  T_1=\log(k/Y_1),\qquad S_1=(\log F_1-\log k)/3.
\]
Then \eqref{eq:interval} asks for
\begin{equation}\label{eq:witness}
 T_1\le\log d\le S_1,\qquad\text{equivalently}\qquad
                 m\le Y_1,\quad md^4\le F_1 .
\end{equation}
On dyades $m\sim M,d\sim D$ meeting these conditions
with $k>Xe^W$, we have $M\le Y_1$, $D\le X^{1/3}$,
$MD>Xe^W/4$, $MD^4/X^2\le e^{-3J}$. Consequently
\eqref{eq:type} with separated divisor weights gives
\begin{equation}\label{eq:marked}
                       \ll_P X L^{O(1)} e^{-3J/8}.
\end{equation}
We need to select a divisor in a way that permits this
separation. Counting every possible choice would have a
different effect on the original sum.

\subsect{Large prime factors}
The bound $Z_1$ for small primes depends on the range of $k$.
We take
\[
  Z_1=X^{\delta/2}\quad(k\le X^{5/4-\delta}),\qquad
  Z_1=e^V\quad(k>X^{5/4-\delta}).
\]
In each case
\[
           S_1-T_1=(5L-4\log k)/3-2J>\log Z_1
\]
for large $X$ at any fixed $C_1$. Write $k=s_1 R$
where $s_1$ contains the full prime powers with $p\le Z_1$.
Then a divisor as in \eqref{eq:witness} exists if and only if
\begin{equation}\label{eq:roughchoice}
       D_1 E_1=R,\qquad E_1\le Y_1,\qquad \log D_1\le S_1
                       \quad\text{for some }D_1,E_1.
\end{equation}
Necessity follows on taking the large parts of $d,m$.
Conversely $\log(D_1s_1)\ge T_1$. Start with $D_1$ and
multiply by the primes of $s_1$ in decreasing order with
multiplicity until the logarithm is at least $T_1$.
No step exceeds $\log Z_1$, so the result works.
This also covers the case with no step.

At cost $O(X/L)$ in absolute value we may suppose that
every prime above $Z_1$ in $k$ is simple, and that there
are at most $B_2\ell$ of them for a large fixed $B_2$.
These estimates apply with any fixed power of $\tau(k)$
chosen in advance. For a square use the argument of
Section~\ref{sec:weighted} on incidences and a harmonic
sum on multiples of $p^2$ for the reference. For too many
distinct primes use $\tau(k)\ge 2^{B_2\ell}$ and
\eqref{eq:mom}. Freeze the two upper bounds on $a,c$ as
in Section~\ref{sec:threshold} before choosing a divisor.

\subsect{Rounding in one direction}
Round the logarithms of primes above $Z_1$ up to multiples
of $\Delta_1=L^{-B_3}$, where $B_3$ is a large fixed
constant. A subproduct has logarithmic error at most
$\eta_1=L^{1-B_3}$. For a given list of counts by rounded
value order the possible splits of these counts between
$D_1$ and $E_1$ in any fixed way. Choose the first that
passes \eqref{eq:roughchoice} with both logarithms rounded
up by this rule, keeping the value of $\log k$ in $S_1$
exact. Each split tests either the empty set or an upper
bound on $\log k$. Thus the condition selecting this
first split is an interval in $\log k$.
All realizations of the chosen counts succeed.

If the exact test succeeds and all rounded tests fail,
take an exact split. Either $\log E_1$ is within $\eta_1$
of $\log Y_1$ from below, or $\log D_1$ within $\eta_1$
of $S_1$ from below. In the first case take $d=D_1s_1$,
in the second $d=D_1$. These are witnesses in
\eqref{eq:witness}, by the width of the interval, and
in the two cases respectively
\begin{equation}\label{eq:strips}
     0\le\log(Y_1/m)\le\eta_1,\qquad
     0\le\log(F_1/(md^4))\le 3\eta_1 .
\end{equation}
Pay for all such witnesses before summing over lists.
Use a positive weight $\tau(m)^h\tau(d)^h$ with $h$
fixed large enough to dominate the number of presentations
$ac=k$. For either strip the difference of the incidence
count and its reference is bounded by \eqref{eq:marked}
times a power of $L$, by rank comparisons.
At fixed $d$ the reference has $O(\eta_1 M+1)$ possible
$m$ on the dyad. Also $M\gg X^{2/3}$ as $d\le X^{1/3}$.
Cauchy's inequality and divisor moments give a total
reference bound
\[
                   \ll X L^{O_h(1)}(\eta_1^{1/2}+X^{-1/3}).
\]
Choose $B_3$ sufficiently large. These bounds pay for both
positive counts at cost $O(X/L)$ with $C_1$ large.

\subsect{The choice on each side}
For a successful split let $b_j$ and $b_j'$ denote the total
and selected counts in class $j$. Average over all realizations
with factor $\prod_j\binom{b_j}{b_j'}^{-1}$.
For $d,m$ the large parts are then recognized separately
by their counts. Write $d_s,m_s$ for their respective
small parts. The stopping rule for the smaller primes
requires $m\le Y_1$ and, if $d_s>1$,
\begin{equation}\label{eq:stop}
         mp>Y_1,\qquad p=P^-(d_s)\ge q=P^+(m_s)
\end{equation}
with $P^+(1)=1$ and $P^+$ the largest prime factor.
Indeed just before the last multiplication the complement
was $mp$. The order condition says all the primes used
were at least as large as those left. Equal primes at the
stopping point give one integer choice. We may keep the
test $md^4\le F_1$ explicitly.

When the large primes are simple, $d,m$ are coprime
except possibly for $p=q$ in \eqref{eq:stop}. In that
case fix $j=v_q(m)$ in $O(L)$ choices and form
\[
                        d'=dp^j,\qquad m'=m/q^j .
\]
Otherwise use $d'=d,m'=m$. These numbers are computed
separately on the two sides. They are used only for the
signs and the restrictions on $a,c$. Since $d'm'=k$
and $(d',m')=1$, every $ac=k$ comes from exactly one pair
of factorizations
\[
        a_1c_1=d',\qquad a_2c_2=m',\qquad
                         a=a_1a_2,\quad c=c_1c_2 .
\]
The coefficient is $f(a_1)\mu(c_1)f(a_2)\mu(c_2)$.
The original modulus in $\mathcal E_n$ is still $md$.

We may now allow large prime squares in this expression,
retaining counts with multiplicity on each side.
Before separating the comparisons the resulting error
has multiplicity at most a fixed power of $\tau(k)$.
Indeed for a given $k$ there is one count list and at most
one selected split, the possible $d$ divide $k$, the
exponent $j$ is determined when needed, and both $d',m'$
divide $k$. The averaging factor is at most one.
Thus the large square bound already proved applies without
multiplying the error by the number of lists.

At fixed list and split, \eqref{eq:stop}, all product
conditions, the frozen upper bounds and \eqref{eq:curve}
are comparisons of functions of the two sides.
For instance $ka^3>X^2L^{-B_0}$ tests the product of
$d a_1^3$ and $m a_2^3$. Separate by ranks and sum the
factorizations on each side, giving coefficient bounds
$\tau(d')\le(1+j)\tau(d)$ and $\tau(m')\le\tau(m)$
in the equality case. We can now use \eqref{eq:marked}.

In the first range there are $O_\delta(1)$ large factors,
hence $L^{O_{\delta,B_3}(1)}$ lists and splits altogether.
In the second range their number is at most
$(1+4L/\Delta_1)^{O(1+B_2\ell)}=\exp(O(\ell^2))$.
The constants in these losses and the other powers of
$L$ are independent of $C_1$. Thus \eqref{eq:marked}
proves the asserted $O_{P,\delta}(X/L)$ estimate in both
ranges with $C_1$ sufficiently large.

%% file: reference.tex
\section{The reference term after selection}\label{sec:reference}

Fix $n$. After the divisor test of Section~\ref{sec:choice}
the possible $c$ at a given $a$ need no longer form an
interval. We shall recover intervals by fixing the large
prime factors of both variables and bounding the cost of
a new endpoint depending on those factors.

\subsect{An endpoint that moves with a prime}
In both ranges now use $Z=e^V$, $V=\sqrt L\,\ell^2$.
Write $a=A_1s_1$, $c=A_2s_2$ with $P^-(A_1A_2)>Z$
and $P^+(s_1s_2)\le Z$. Put $R=A_1A_2$. Since
$S_1-T_1>V$, \eqref{eq:roughchoice} is valid at this
cutoff and says precisely
\begin{equation}\label{eq:endpoint}
 \log k\le M_0(R),\qquad
           M_0(R)=\max_{\substack{DE=R\\ E\le Y_1}}
                                         (\log F_1-3\log D).
\end{equation}
The two choices of $J$ are kept on separate intervals
of $\log k$ as before.

We have $\rho(R)\le r_V(A_1)r_V(A_2)$ with $r_V$ as
in \eqref{eq:harm}. We may restrict $R$ to be squarefree
at harmonic cost $O_P(L^{O(1)}/Z)$ by summing on multiples
of prime squares, before any expansion. For every interval
$\cJ$ of length one we claim
\begin{equation}\label{eq:movend}
  \sum_{\substack{0.9L\le\log R\le3L,\ R=A_1A_2\
                                 \text{squarefree}\\
                    M_0(R)-\log R\in\cJ}}
             \frac{r_V(A_1)r_V(A_2)}{A_1 A_2}
                                  \ll_P L/V^2 .
\end{equation}
Mark a prime $p\mid R$ with weight $\log p$ and divide
by $0.9L$ for an upper bound. For a mark in $A_1$ fix
$A_1/p$ and $A_2$. As $\log p$ increases, any assignment
of the marked prime to $D$ or $E$ in \eqref{eq:endpoint}
can only lose eligibility, and its value in the maximum
is nonincreasing. The maximum minus $\log R$ therefore
decreases by at least the increase in $\log p$.
Thus the possible logarithms of $p$ lie in an interval
of length at most one. Sum $r_V(p)(\log p)/p$ there
at bounded cost by Chebyshev's estimate. The two remaining
variables cost $O_P((L/V)^2)$ by \eqref{eq:harm}.
A mark in $A_2$ is identical. This proves \eqref{eq:movend}
without counting all factorizations in the maximum.

\subsect{Expanding both small parts}
We prove the bound $O_P(L\ell^2/V^2)$ for the deleted
reference per $n$, even taking the absolute value after
summing the two signed small parts for each $A_1,A_2$.
Put $D_0=100 V\ell=o(L)$. We may take
$\log s_1,\log s_2\le D_0$ at cost $O_P(L^{-20})$.
Indeed Rankin's estimate on either small part at exponent
$1/V$ gives the factor $e^{-D_0/V}=L^{-100}$. The majorant
Euler product for the two small parts is $O_P(V^2)$,
since the sum of the linear terms at good primes is
\[
  \le \sum_{p\le Z}\frac{(1+\chi(p))(1+p^{1/V})}{p}
                             \le2\log V+O_P(1),
\]
using $p^{1/V}-1\ll(\log p)/V$ there. The higher terms
have bounded sum. The two large parts cost $O_P((L/V)^2)$.
On the remaining range \eqref{eq:curve} and $k>Xe^W$
imply $\log A_1,\log A_2\ge L/8$ and
$0.9L\le\log R\le3L$. We keep these as outer restrictions.

Since $(R,s_1s_2)=1$, the small part coefficient is
$f(s_1)\mu(s_2)\rho(s_1s_2)$ on $P^+(s_1s_2)\le Z$,
extended by zero otherwise. It is the two-variable
convolution, for
\begin{equation}\label{eq:expand}
                     s_1=i h l,\qquad s_2=j h' l',
\end{equation}
of $u(i)u(j)$ from \eqref{eq:pnt}, $r_V(h)r_V(h')$
and a correction $g_Z(l,l')$ satisfying \eqref{eq:correct}
uniformly. Indeed the Euler factors of $u$ and $r_V$
cancel above $Z$, and below it the linear terms agree
outside the fixed exceptional primes. Thus the restrictions
on the small prime factors are included in the coefficients.
After expanding we impose no coprimality with $R$ on
$i,j,h,h',l,l'$. We may suppose $\log(ll')\le D_0/2$,
since the tail in harmonic weight saves $e^{-D_0/8}$
by \eqref{eq:correct}, against at most powers of $L$.

\subsect{The oblique cuts}
For fixed outer variables in \eqref{eq:expand} we have
intervals in $\log i,\log j$ from $a,c\le R_n$ and
the two bounds $D_0$ on the small parts. We may include
$a,c>X^{1/4}$, already implied. Write each upper bound
on $\log k$ as one minus its complementary lower bound,
including \eqref{eq:endpoint}. The remaining tests in each
term have the form
\[
      \alpha_\nu\log i+\beta_\nu\log j\ge B_\nu ,
      \qquad (\alpha_\nu,\beta_\nu)\in\{(1,1),(4,1),(1,4)\},
\]
allowing strict inequalities. The two unequal pairs come
from \eqref{eq:curve}. Each $B_\nu$ is obtained by subtracting
the corresponding linear combination of
$\log(A_1 h l),\log(A_2 h'l')$ from a fixed threshold,
except that one threshold can be $M_0(R)$.

If $B_*=\max B_\nu\ge0$, the inner sum of $u(i)u(j)/(ij)$
is $\ll_{P,N}(1+B_*)^{-N}$ for every fixed $N$.
On $i\ge j$ the interval for $\log i$ has lower endpoint
at least $\max(\log j,B_*/5)$ after restriction. Sum first
in $i$ by \eqref{eq:pnt} with $N+4$, then absolutely in
$j$ using $\sum_{j\le e^t}|u(j)|/j\ll(1+t)^2$.
Interchange $i,j$ for the other half. Sum over $A_1,A_2$
in unit intervals of $B_*$, choosing a maximizing index.
For a fixed threshold use the interval estimate of
\eqref{eq:harm} on $A_1$ and the total estimate on $A_2$.
For the varying one use \eqref{eq:movend}. In either case
the cost per interval is $O_P(L/V^2)$. The weights on
$h,h'$ cost $O_P(\ell)$ each since $\log h,\log h'\le D_0$.
This gives the required bound upon summing the intervals
and the corrections.

If all thresholds are negative, or none is present, the
two intervals separate. By \eqref{eq:pnt} each harmonic
sum on an interval is bounded by a constant times
$\sum_t(1+|t|)^{-4}$ over its finite endpoints, taking
partial sums below zero to be zero. For an endpoint from
the restrictions on $a$, sum first in $A_1$ by
\eqref{eq:harm}, then in $h$, for a cost $O_P(\ell/V)$.
For the artificial endpoint $D_0-\log(hl)$ sum first in
$h$. The term $h=1$ costs $O_P(D_0^{-4})$ by the bound
on $l$, and the others $O_P(1/V)$ by \eqref{eq:harm}.
After summing in $A_1$ this costs $O_P(L/V^2)$.
Do the same for the second interval and use positivity
to drop the outer threshold conditions in these upper
bounds. The result is
\[
              \ll_P(\ell/V+L/V^2)^2\ll_P L\ell^2/V^2 .
\]
This completes the reference estimate.

\begin{proof}[Conclusion of Theorem~\ref{th:div}]
The total deleted reference is $O_P(X/\ell^2)$.
Its difference from the deleted incidence sum is
$O_{P,\delta}(X/L)$ by Section~\ref{sec:choice}.
Both are $o(X)$. Apply Theorem~\ref{th:three} with
$W=\sqrt L/\ell$ to obtain the assertion.
\end{proof}

The remaining sum includes sizes near $a,b,c=X^{2/3}$,
where \eqref{eq:interval} is empty. The proof gives no
cancellation estimate of size $o(X)$ for that sum.

%% file: references.tex
\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with
the research, proofs, writing, literature searches, code
and internal reviews. The supplement \texttt{exchanges.py}
tests finite instances of the assignments and bounds
$\etastar$ using rational arithmetic. The file
\texttt{FactorBands.lean} checks identities of arithmetic
functions and selected scalar inequalities. The analytic estimates lie outside these
checks. The proofs are proposed arguments. No part is
claimed to have been verified and understood by a human.